\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Undecidability of attraction in bimatrix replicator dynamics},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\Int}{int}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\sig}{\Sigma^0_1}

\newcommand{\eps}{\varepsilon}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\cv}{\operatorname{conv}}
\allowdisplaybreaks[2]
\title{Undecidability of attraction\\ in bimatrix replicator dynamics}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
A sink of the preference graph of a bimatrix game determines a union of faces of the mixed strategy space. Can one decide whether the replicator flow attracts a neighborhood uniformly to this union? We prove undecidability for integer payoffs with no ties against pure actions. The graph has a unique sink, which omits just one vertex. Every forward orbit except that vertex approaches the union. The undecidable part is Lyapunov stability.

We encode a Turing machine in the times spent near successive pure profiles. For a fixed rational payoff table, every backward orbit trapped near the union and outside it yields a two-sided computation. Conversely, the multiplicative ergodic theorem lets us lift a computation to a true backward orbit. On the resulting family a hierarchy of finite linear programs certifies every positive instance. No computable function of the payoff table bounds the first successful level.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Introduction}

Consider a game in which the only pure profile outside a sink is a single corner. The content of the sink consists of the faces on which at least one player assigns zero probability to the action at that corner. Suppose that every initial condition except the corner itself approaches this set. Can points $z_m$ approaching the set have images $\varphi_{t_m}z_m$ a fixed positive distance away at times $t_m\to\infty$? We show that no algorithm can decide this question from the two payoff matrices.

In four-by-four games, a heteroclinic threshold can change attraction while all pure comparisons remain fixed~\cite[Theorem~1.1]{YuanSunThreshold}. Weighted payoff inequalities certify attraction in bimatrix games~\cite[Theorems~2.3 and~3.2]{YuanSunCertificates}. In general, minimal attractors coincide with isolated sink chain components~\cite[Theorem~2.3 and Corollary~2.4]{YuanSunMergers}. Two restrictions lead to finite tests. A local source characterizes failure of attraction in two-row games and strict three-by-three games~\cite[Theorems~2.1 and~4.1]{YuanSunSmall}. When both double-difference matrices have rank at most one, four cells suffice to witness failure~\cite[Theorem~1.1]{YuanSunLowRank}.

With more players, the existence of a minimal attractor for rational games is~$\Sigma^0_3$-complete~\cite[Theorem~1.3]{YuanSunArithmetic}. Even with a fixed number of binary-action players and a unique minimal attractor, detecting positive entropy on that attractor can be~$\sig$-complete~\cite[Theorem~1.3]{YuanSunEntropy}. Here we fix the number of players at two, allow the numbers of actions to vary and ask about a specific union of faces.

Biggar and Shames~\cite[Theorem~5.2]{BS} place the content of a sink in a single chain component. Biggar and Papadimitriou~\cite{BP} identify local sources as an obstruction to attraction. Our games have no such source. Other computational questions concern reachability along a prescribed trajectory~\cite{AFP} and the probability of convergence to a strict pure equilibrium~\cite{Hirota}. Uniform attraction quantifies over all initial conditions in a neighborhood, including those on smaller faces. A simulation along a chosen orbit leaves open what these other initial conditions can do.

\subsection{The decision problem}

For payoff matrices~$A,B$, the replicator flow~$\varphi_t$ on the product~$X$ of the two probability simplices solves
\[
 \dot x_i=x_i((Ay)_i-x^{\mathsf T}Ay),\qquad
 \dot y_j=y_j((B^{\mathsf T}x)_j-x^{\mathsf T}By).
\]
Every product face and its relative interior are invariant in both time directions. All neighborhoods are relative to~$X$. In the \emph{preference graph} on pure profiles, a unilateral change gives a directed edge if it weakly increases the deviating player's payoff. A \emph{sink} is a strongly connected component with no outgoing edge. For a sink~$H$ put
\[
 K=\cont(H)=\{(x,y):\supp x\times\supp y\subseteq H\},\qquad
 Z(x,y)=\sum_{(i,j)\notin H}x_i y_j.
\]
The \emph{content}~$K=Z^{-1}(0)$ is a finite union of faces.
\begin{definition}
A nonempty compact invariant set~$D$ is \emph{attracting} if it has a neighborhood~$U$ such that
\begin{equation*}
 \lim_{t\to\infty}\sup_{x\in U}\dist(\varphi_t x,D)=0\,.
\end{equation*}
A \emph{minimal attractor} is an attracting set with no proper attracting subset. We allow~$D=X$.
\end{definition}

\begin{definition}
A \emph{local source} for~$H$ is a point of~$K$ that is a quasi-strict Nash equilibrium of the game with all payoffs negated on some subgame face~$J\not\subseteq K$ containing the point. In the original game, each player's actions in use have equal payoff and every unused action available in~$J$ pays strictly more.
\end{definition}

Uniform attraction implies Lyapunov stability by continuity on bounded time intervals. Conversely, given stability and pointwise attraction on a neighborhood, take a compact subneighborhood. Fix a tolerance and use stability to choose a smaller open neighborhood guaranteeing that tolerance for all future times. The preimages of this neighborhood under forward maps have a finite subcover. The latest of these times works uniformly.

\begin{theorem}[Main reduction]\label{main}
There is a total computable map from deterministic Turing machines~$\mathcal T$ to explicit rational bimatrix games. The unique sink~$H$ consists of all pure profiles except~$(*,*)$. Write $K=\cont(H)=\{x_*y_*=0\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
 \item If $\mathcal T$ halts from every configuration, $K$ is a minimal attractor.
 \item If $\mathcal T$ has an infinite run, some $z\notin K$ satisfies $\dist(\varphi_{-t}z,K)\to0$ as $t\to\infty$. Thus $K$ is Lyapunov unstable.
 \item In both cases every forward orbit except the corner~$(*,*)$ approaches~$K$, and there is no local source for~$H$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{main:conseq}
For a given sink, each of attraction, minimal attraction and Lyapunov stability of its content is~$\sig$-hard. Each complement is~$\Pi^0_1$-hard and is not computably enumerable. The reductions are computable many-one reductions. Integer payoffs suffice.
\end{corollary}

The source problem allows arbitrary initial states and two-way infinite tapes. We use Hooper's immortality theorem~\cite{Hooper}, the tape convention in~\cite{Kari} and the explicit many-one formulation in~\cite[Theorem~8.13]{Oll}. Mortality, or halting from every configuration, is~$\sig$-complete. Thus the corollary follows from Theorem~\ref{main} by clearing denominators, which only rescales time.

Sections~\ref{sg:sec}--\ref{sg:extra} recover a recurrence for residence times from backward orbits of one fixed game. Sections~\ref{pr:sec} and~\ref{gd:sec} encode the machine in that recurrence. Section~\ref{ctl:shadowsec} constructs a true orbit from an infinite run, and Section~\ref{end:sec} proves the theorem. Section~\ref{iso:strict} removes ties. Section~\ref{iso:path} gives a sufficient linear test that is complete on the constructed family.

\subsection{Two facts about attracting sets}

\begin{lemma}[Backward criterion]\label{pre:back}
A nonempty compact invariant set~$D$ is attracting if and only if some compact neighborhood~$B$ satisfies
\[
 \{z:\varphi_{-t}z\in B\text{ for every }t\ge0\}=D.
\]
If the alpha-limit set of~$z$ meets an attracting set, then~$z$ belongs to that set.
\end{lemma}
\begin{proof}
Apply uniform attraction to the points $\varphi_{-t}z$, along a subsequence for the last assertion. Conversely, if points arbitrarily near~$D$ leave $\Int B$, their first exit times tend to infinity by continuity. A limit of exit points lies on the boundary and has its entire past in~$B$, a contradiction. Thus the future of some neighborhood stays in~$B$. Failure of uniform convergence gives the same contradiction by taking endpoints a fixed distance from~$D$ at times tending to infinity.
\end{proof}

Equivalently, for $F=\varphi_1$ one can take a compact neighborhood~$B$ with $F(B)\subset\Int B$ and $D=\bigcap_{k\ge0}F^k B$. Indeed, inside any sufficiently small open neighborhood choose a compact neighborhood $B_0$ whose iterates stay inside it and with $F^mB_0\subset\Int B_0$. Thicken $F^jB_0$ slightly for $1\le j<m$ to obtain $F(B_{j-1})\subset\Int B_j$ and $F(B_{m-1})\subset\Int B_0$. Compactness permits the choices in reverse order. Take the union. Conversely, nested compactness gives uniform attraction at integer times, and continuity over one time unit suffices. On a face meeting~$D$ the same construction works by restriction. The complement of the basin in that face, if nonempty, attracts in reverse time, as one sees by taking the complement of the relative interior of a trapping neighborhood.

\begin{lemma}\label{pre:face}
Every attracting set contains the content of a sink. If it contains one vertex of~$H$, it contains~$\cont(H)$. Consequently an attracting content is minimal.
\end{lemma}
\begin{proof}
In the relative interior of a face use log ratios to one reference action per player. The velocity of each log ratio is a payoff difference independent of that player's coordinates. The flow therefore preserves Lebesgue volume in these coordinates. Choose a face of least dimension meeting the attracting set. If its dimension is positive, the intersection has a compact trapping neighborhood inside the relative interior. Strict trapping leaves a nonempty open set outside the image, contradicting finite volume preservation.

Thus the set contains a vertex. It is closed under weak improvements. Interior points of a strict edge converge backward to its tail, and on a tied edge all points are stationary, so the intersection there is relatively open and closed. This gives a whole sink. Induct on the dimension of a face whose vertices are all included. Once its boundary is included, any omission gives a nonempty compact reverse attractor in the relative interior, contradicting volume preservation again. Indeed, if the whole face were in the basin, compactness and stability would give uniform attraction of the invariant face. Finally, an attracting subset of~$\cont(H)$ must contain a vertex of~$H$.
\end{proof}

\section{Backward orbits and their limiting paths}\label{sg:sec}

We reverse time, so the actual game has payoffs $(-R,-S)$ and the equations below use $(R,S)$. The core actions are $I_0=\{A_k,B_k,C_k:0\le k<n\}$, with cyclic indices. A rational matrix~$M$ and rational vectors~$d,e$ satisfy
\begin{equation}\label{sg:base}
 M_{ii}=0,\quad M_{ij}\ne0,\quad M_{ij}+M_{ji}<0\quad(i\ne j),
 \qquad \min(d_i,e_i)<0\quad(i\in I_0).
\end{equation}
Write $i\to j$ for $M_{ji}>0$. We require precisely the arrows
\begin{equation*}
 A_k\to B_k,\qquad A_k\to C_k,\qquad B_k\to C_k,\qquad C_k\to A_{k+1}.
\end{equation*}
The construction uses no nonsingularity assumption on principal submatrices.

\subsection{The two payoff matrices}

Add actions $*,o$ for the row player and $*$ for the column player. Put $D=1+\max_i\{|d_i|,|e_i|\}$, $M_0=\max_{ij}|M_{ij}|$ and choose rational $\Lambda>2+2M_0+2D$. For small rational $\eta>0$ set
\begin{equation*}
\begin{array}{lll}
 R_{ij}=M_{ij}+\eta d_j, & S_{ij}=M_{ji}+\eta e_i & (i,j\in I_0),\\
 R_{i*}=-\Lambda ,& S_{i*}=0 &(i\in I_0),\\
 R_{*j}=0,& S_{*j}=-\Lambda  &(j\in I_0),\\
 R_{oj}=-\Lambda ,& S_{oj}=0 &(j\in I_0\cup\{*\}),\\
 R_{**}=0,& S_{**}=0.&
\end{array}
\end{equation*}
Let $\mu=\min_{i\ne j}|M_{ij}|$ and $\sigma=\min_{i\ne j}(-M_{ij}-M_{ji})$. Require $\eta D<\mu/4$.

\begin{lemma}\label{sg:pure}
The unique sink consists of every vertex except $(*,*)$. With $p=x_*$ and $q=y_*$ we have $Z=pq$ and $K=\{pq=0\}$.
\end{lemma}
\begin{proof}
The omitted corner has no incoming edge. From any other profile one can switch to row~$o$ and then to column~$*$, since the dummy row minimizes reverse row payoff and all columns tie there. From $(o,*)$ one can reach each $(i,*)$ for $i\in I_0$. For every core arrow $j\to i$ we have $M_{ji}<0<M_{ij}$, giving paths in the original game
\begin{equation*}
 (i,*)\to(i,j)\to(j,j),\qquad (i,i)\to(i,j)\to(j,j).
\end{equation*}
Every core action has an outgoing arrow, so all diagonal profiles are reachable. Each off-diagonal core profile is reachable from a diagonal one in its row or column because at least one of $M_{ij},M_{ji}$ is negative. For each $j$ choose $j\to i$, giving $(i,j)\to(*,j)$. All of row~$o$ is reachable as well.
\end{proof}

\subsection{Loss of mass away from the diagonal}

Call a backward orbit \emph{confined} if $0<pq\le1/4$ throughout $t\ge0$ in reverse time. Write $I,J\subseteq I_0$ for its fixed core supports. From now on $X,Y$ denote cumulative core probabilities,
\begin{equation*}
 X_i(t)=\int_0^t x_i(s)\,ds,\quad
 Y_i(t)=\int_0^t y_i(s)\,ds,\quad
 (P,Q,O)(t)=\int_0^t(p,q,x_o)(s)\,ds .
\end{equation*}
Here $O$ is bounded since $x_o(t)/p(t)=(x_o(0)/p(0))e^{-\Lambda t}$. For $i\in I$, $j\in J$, with initial log ratios $\xi_i,\zeta_j$,
\begin{equation}\label{sg:ratios}
 \begin{aligned}
 \log (x_i/p)&=\xi_i+(MY)_i+\eta d\cdot Y-\Lambda Q,\\
 \log (y_j/q)&=\zeta_j+(MX)_j+\eta e\cdot X-\Lambda P.
 \end{aligned}
\end{equation}
Let $m=\sum_{i,j\in I_0,\,i\ne j}x_i y_j$. Differentiating gives
\begin{equation}\label{sg:bound}
 \begin{aligned}
 (\log pq)'&\ge \sigma m+
 \Lambda (p+q-2pq)+\Lambda x_o(1-q)
 \\ &\quad -\eta\big[(1-p-x_o)d\cdot y+(1-q)e\cdot x\big]\\
 &\ge \sigma m+\tfrac \Lambda 2(p+q)-2\eta D .
 \end{aligned}
\end{equation}
We pair $d,e$ only with core coordinates and use $2pq\le\sqrt{pq}(p+q)$. In particular,
\begin{equation}\label{sg:fixed}
 -\log pq+\sigma\int_0^t m+\tfrac \Lambda 2(P+Q)\le 2\eta Dt-\log(p(0)q(0)).
\end{equation}
Removing the matched mass $x_i y_i$ from both marginals at each time gives $\|X-Y\|_1\le2\int_0^t m+P+Q+O$.

\begin{lemma}[Exclusion of concentration]\label{sg:freeze}
One can compute $\eps,\eta_0>0$ such that for $0<\eta\le\eta_0$ every confined orbit eventually satisfies
\begin{equation*}
 \max_i\max(X_i(t),Y_i(t))\le (1-\varepsilon)t .
\end{equation*}
The starting time may depend on the orbit.
\end{lemma}
\begin{proof}
Choose rational $0<\eps<1/10$ with $4\eps(\mu+M_0)<\mu/4$. If $X_i/t,Y_i/t\ge1-4\eps$, then for $j\ne i$ both $(MX)_j/t$ and $(MY)_j/t$ have the sign of $M_{ji}$ and magnitude greater than $3\mu/4$. By~\eqref{sg:fixed} and the marginal bound we can reduce $\eta_0$ effectively so that eventually
\begin{equation*}
 \begin{gathered}
 \|X-Y\|_1/t<\varepsilon,\quad
 (P+Q+O)/t<\varepsilon/2,\quad
 \\ (-\log pq+\Lambda (P+Q))/t<\mu/8,\quad \eta D<\mu/16 .
\end{gathered}
\end{equation*}
Take $t$ large enough that all initial log ratios have magnitude below $\mu t/16$. During such simultaneous concentration no $j\ne i$ in $I\cup J$ can have $M_{ji}>0$. Its log ratio in~\eqref{sg:ratios} would exceed $\mu t/2$, yet is at most $-\log pq$. All other core probabilities off~$i$ are at most $e^{-\mu t/2}$.

If the conclusion fails at a sufficiently late $t_0$, both proportions are at least $1-2\eps$. While simultaneous concentration persists,
\begin{equation*}
 t-\min(X_i(t),Y_i(t))
 \le 2\varepsilon t_0+ (P+Q+O)(t)
 + |I_0|\int_{t_0}^{\infty}e^{-\mu s/2}\,ds <3\varepsilon t .
\end{equation*}
Continuity extends concentration indefinitely. All core probabilities off~$i$ are then integrable. If $d_i<0$, the first log ratio for~$i$ is at most $O(1)+\eta d_iY_i(t)$, making $x_i$ integrable too. If $e_i<0$, the same contradiction holds for $y_i$. One case must occur by~\eqref{sg:base}.
\end{proof}

\subsection{The limit as the parameter vanishes}

\begin{theorem}\label{sg:limit}
Suppose there are confined orbits for a sequence $\eta_l\downarrow0$. On a subsequence with fixed supports $I,J$ there are scales $T_l\to\infty$ with
\begin{equation*}
 T_l^{-1} X(T_lt),\quad T_l^{-1}Y(T_lt)
 \longrightarrow W(t)
\end{equation*}
locally uniformly on $[0,\infty)$. The limit satisfies
\begin{equation}\label{sg:fluid}
 \begin{gathered}
 W(0)=0,\quad W_i\text{ nondecreasing},\quad W_i=0\quad(i\notin I\cap J),\\
 \sum_i W_i(t)=t,\qquad \max_i W_i(t)\le(1-\eps)t,\\
 (MW)_i\le0\quad(i\in I\cup J),\qquad
 W_i'>0\ \Longrightarrow\ (MW)_i=0\quad\text{a.e.}
 \end{gathered}
\end{equation}
Also $(d+e)\cdot W\ge0$. If for each fixed parameter $d\cdot Y,e\cdot X\ge-o(t)$, then $d\cdot W,e\cdot W\ge0$ separately.

Every path satisfying~\eqref{sg:fluid} is piecewise linear on $(0,\infty)$ with locally finitely many switches. Its velocities are coordinate vectors in the repeated order $A_k$, optionally $B_k$, then $C_k$, followed by $A_{k+1}$. In particular, $I\cap J$ contains every $A_k,C_k$.
\end{theorem}
\begin{proof}
Choose $T_l$ so large that the initial constants, the bound on~$O$ and the starting time in Lemma~\ref{sg:freeze} are $o(T_l)$. By~\eqref{sg:fixed}, the rescaled marginal difference, $P,Q$ and $-\log pq$ tend locally uniformly to zero after division by $T_l$. Lipschitz compactness gives the first two lines of~\eqref{sg:fluid}. The upper bound $-\log pq$ on the log ratios gives the score inequalities by~\eqref{sg:ratios}. A strictly negative score makes the corresponding probabilities exponentially small on a neighborhood, so the coordinate is locally constant. The optional lower bounds pass to the limit by enlarging $T_l$ as necessary. In general, integrating the first inequality of~\eqref{sg:bound} gives
\begin{equation*}
 d\cdot Y+e\cdot X
 \ge \eta^{-1}\log(p(0)q(0))-D(P+Q+O).
\end{equation*}
Choose $T_l$ also so that $|\log(p(0)q(0))|/(\eta_l T_l)\to0$.

Fix $t>0$ and put $F=\{i\in I\cap J:(MW(t))_i=0\}$. Only these coordinates can grow near~$t$. For small $s>0$ the increment $v=W(t)-W(t-s)$ is nonnegative, supported on $F$ and satisfies $(Mv)_F\ge0$. Since
\begin{equation*}
 0\le v^{\mathsf T}Mv\le-\sigma\sum_{i<j}v_i v_j
\end{equation*}
we have $v=s\mathbf e_i$ for a single~$i$, independent of~$s$ by monotonicity. Every other $j\in F$ satisfies $M_{ji}>0$. If $F=\{i\}$, the velocity continues unchanged. With one successor~$j$, the inequality $(M(W(t+s)-W(t)))_j\le0$ forces velocity $\mathbf e_j$ on the right. With two successors, $i=A_k$ and $C_k$ has positive entries against both $A_k,B_k$, forcing $\mathbf e_{C_k}$ instead. Thus no positive time is an accumulation point of switches. A final ray or a first segment starting at zero would violate the concentration bound. The order therefore extends indefinitely in both directions.
\end{proof}

\begin{corollary}\label{sg:support}
For all sufficiently small $\eta>0$ every confined orbit uses every $A_k,C_k$ on both sides. The cutoff is effective.
\end{corollary}
\begin{proof}
The first assertion follows by contradiction from Theorem~\ref{sg:limit}. We give the finite test behind effectivity, also used in Section~\ref{sg:extra}. For fixed $I,J$ sample a candidate path on $[0,N]$ at mesh $1/N$. Impose zero initial values, monotonicity, zero coordinates outside $I\cap J$, total increments at most elapsed time and the concentration bound. With a fixed computable rational $C>1$ allow a deficit $Ct/N$ in total mass and an upper error $Ct/N$ in the score inequalities. Impose $(d+e)\cdot W\ge0$. If at a left endpoint $(MW)_i<-2C(1+t)/N$, require zero increment of~$W_i$ on that step.

These are Boolean combinations of rational linear constraints. Feasibility at unbounded levels gives by interpolation and diagonal compactness a path satisfying~\eqref{sg:fluid}. Indeed, a strictly negative limiting score forces zero increments on each sufficiently small closed subinterval of its negativity set. The same argument permits the closed complement of any finite union of rational open conditions on sampled values, taking $N$ divisible by their time denominators. Thus missing mandatory actions, or failure of conditions covering all limiting paths, eventually gives infeasibility. The estimates through~\eqref{sg:loss} below, which require no support assumption, supply $C$ and show that every confined orbit for $\eta\le1/N$ sufficiently small gives a feasible table via its fixed-parameter limit. This proves effectivity without a rate of convergence for individual orbits.
\end{proof}

\section{A clock for the residence times}\label{clk:sec}

\subsection{The core matrix}

Fix $n\ge4$ and rational $g\ge2,L\ge1$ with $g^{n-1}\ge10^4 L^2$. Each group is ordered as $A_i,B_i,C_i$. Set
\begin{equation*}
 \gamma=\frac18,\qquad \epsilon=\delta=\frac1{16},\qquad
 h=(2-1/(2L),1,1),\qquad H_g=\sum_{j=1}^{n-2}g^j ,
\end{equation*}
\begin{equation*}
 v=\frac{2L+8L^2+2\epsilon H_g}{(1-\gamma)g^{n-1}},\qquad
 p_c=\frac{g^{n-1}-2\delta H_g}{2}.
 \tag{C1}\label{C1}
\end{equation*}
The diagonal blocks and off-diagonal row triples against group~$j$ are
\begin{equation*}
 M_{i,i}=\begin{pmatrix}
 0&-2L&-8L^2\\
 1&0&-2L\\
 2&1&0
 \end{pmatrix},
\end{equation*}
\begin{equation*}
\begin{aligned}
 M_{A_i,j}&=
 \begin{cases}
 v(-2\gamma-1/(2L),-\gamma,1),&j=i-1,\\
 -\epsilon h,&j\ne i,i-1,
 \end{cases}\\
 M_{C_i,j}&=
 \begin{cases}
 -p_c h,&j=i+1,\\
 -\delta h,&j\ne i,i+1,
 \end{cases}\\
 M_{B_i,j}&=-(r_{ij},s_{ij},t_{ij})\qquad (j\ne i).
\end{aligned}
\tag{C2}\label{C2}
\end{equation*}
All $r_{ij},s_{ij},t_{ij}$ are strictly positive rationals. Since $H_g<g^{n-1}$, we have $p_c\ge7g^{n-1}/16$ and $v<1$. The sole positive cross-group entry per group is $M_{A_{i+1},C_i}=v$, paired with $-p_c(2-1/(2L))$. Thus the matrix satisfies~\eqref{sg:base} with respect to the diagonal and pair sums. Its positive entries give the auxiliary graph
\begin{equation*}
 A_i\to B_i,\qquad A_i\to C_i,\qquad
 B_i\to C_i,\qquad C_i\to A_{i+1}.
 \tag{C3}\label{C3}
\end{equation*}

\subsection{An exact geometric progression}

On a subset~$J$ of the core consider a locally absolutely continuous cumulative time vector~$W$ with nonnegative entries, $\sum W_d(t)=t$, and
\begin{equation*}
 \begin{gathered}
 W'(t)\in\Delta(J),\qquad \supp W'(t)\subseteq\arg\max_{d\in J}(MW(t))_d\quad\text{a.e.},\\
 \max_{d\in J}(MW(t))_d=0\qquad (t>0).
 \end{gathered}\tag{C4}\label{C4}
\end{equation*}
Suppose $\max W_d(t)\le(1-\kappa)t$ for some $\kappa>0$.

\begin{lemma}\label{clk:order}
The path visits the groups cyclically, using $A_i,C_i$ or $A_i,B_i,C_i$ in each. Its velocity is a coordinate vector between switches, which are locally finite on $(0,\infty)$. All $A_i,C_i$ belong to~$J$.
\end{lemma}
\begin{proof}
Extend $W$ by zeros. The local increment argument in Theorem~\ref{sg:limit} applies verbatim with both supports equal to $J$ and concentration constant $\kappa$.
\end{proof}

Index consecutive groups by $k\in\Z$, with label $k\bmod n$. Write $a_k,b_k,c_k$ for the three durations, with $b_k=0$ for a skipped action. Define
\[
 T_k=2a_k+b_k,\qquad Q_k=c_k-a_k/(2L),\qquad
 U_k=T_k+Q_k=h\cdot(a_k,b_k,c_k).
\]
The subscript distinguishes $Q_k$ from the cumulative star probability~$Q$.

\begin{lemma}\label{clk:pf}
For every such path there is $c_*>0$ with
\begin{equation*}
 T_k=Q_k=c_* g^k\qquad(k\in\mathbb Z).
 \tag{C5}\label{C5}
\end{equation*}
For an infinite forward sequence in this order obeying the same score rules after a finite start, the ratios $T_k/(c_*g^k),Q_k/(c_*g^k)$ tend exponentially to one for some $c_*>0$.
\end{lemma}
\begin{proof}
From its last exit until its next entry, the score of~$C_i$ loses $p_cU$ in the next group and $\delta U$ in the other intervening groups. It then gains $2a_k+b_k$. Both endpoints have zero score. Hence
\begin{equation*}
 T_k=p_cU_{k-n+1}+\delta\sum_{j=k-n+2}^{k-1} U_j.
 \tag{C6}\label{C6}
\end{equation*}
After leaving~$A_{i+1}$ the score loses $2Lb+8L^2c=2LT+8L^2Q$ in its own group and $\epsilon U$ in ordinary intervening groups. It gains $v(Q_k-\gamma T_k)$ in group~$i$ just before reentry. Thus
\begin{equation*}
 v(Q_k-\gamma T_k)=
 2LT_{k-n+1}+8L^2Q_{k-n+1}
 +\epsilon\sum_{j=k-n+2}^{k-1}U_j .
 \tag{C7}\label{C7}
\end{equation*}
In particular $Q_k>\gamma T_k>0$, since $2Lb+8L^2c>0$.

Computing $T_k$ first, both new quantities are strictly positive linear combinations of the preceding $n-1$ pairs. The transition matrix~$F$ on these pairs has $F^{n-1}>0$ entrywise. Equation~\eqref{C1} makes $T_k=Q_k=g^k$ an exact solution, so its Perron root is~$g$. Perron--Frobenius theory gives the one-sided assertion. Every state of a two-sided solution lies in all the images of the nonnegative cone under positive powers of~$F$. The columns of these powers, normalized to sum one, converge to the same positive vector. The intersection is therefore the Perron ray.
\end{proof}

\subsection{A recurrence with a positive part}

Put $i=k\bmod n$. For $B_i\in J$ let $D_k\ge0$ be the negative of its score on entry to group~$i$, and write
\begin{equation*}
 w_k=1-2D_k/T_k,\qquad u_k=\max(0,w_k).
\end{equation*}
For $B_i\notin J$ put $u_k=0$ and impose no equation on $w_k$. Under~\eqref{C5},
\begin{equation*}
 b_k=T_k u_k,\qquad a_k=T_k(1-u_k)/2,\qquad
 c_k=T_k(1+(1-u_k)/(4L)) .
 \tag{C8}\label{C8}
\end{equation*}
Indeed, while $A_i$ runs, the scores of $B_i,C_i$ rise at rates $1,2$. If present and $D_k<T_k/2$, action $B_i$ takes over at time $D_k$ within the group and runs for $T_k-2D_k$. Otherwise the switch goes directly to $C_i$. At equality, using $B_i$ would raise the score of~$C_i$ above zero.

Even if a present $B_i$ is skipped, its negative score at group exit is
\begin{equation*}
 2Lc_k+\max(0,D_k-T_k/2)=
 2LQ_k+\tfrac12 T_k(1-w_k).
\end{equation*}
Consequently, writing $j=i-l\bmod n$ in each summand, we obtain
\begin{equation*}
\begin{split}
 w_k={}&1-(4L+1)g^{-n}+g^{-n}w_{k-n}\\
 &-\sum_{l=1}^{n-1}g^{-l}
 \left[r_{ij}(1-u_{k-l})+2s_{ij}u_{k-l}
 +t_{ij}(2+(1-u_{k-l})/(2L))\right].
\end{split}
\tag{C9}\label{C9}
\end{equation*}
The bound $w_k\le1$ follows from $D_k\ge0$. There is also a uniform lower bound since previous group lengths are at most $2T_{k-l}$ and decrease geometrically into the past. For fixed outputs~$u$, the difference of two solutions contracts by $g^{-n}$ per cycle, so there is at most one bounded two-sided solution on present rows.

Conversely, take a bounded two-sided solution with the stated absence convention, $u_k=\pos{w_k}$ and $w_k<1$ on present rows. Concatenate the intervals~\eqref{C8} with scale~\eqref{C5}, starting at time zero in the limit $k\to-\infty$. Assign zero scores on active intervals for $A,C$ and entry scores $-T_k(1-w_k)/2$ for present $B$ rows. The three recurrences make these assignments consistent under integration of the columns of~$M$. An $A$ score rises only during the preceding $C$ interval. A $C$ score recovers only within its group, and the preceding comparison handles $B$, including a tie of zero duration. All scores tend to zero at the origin, hence equal $MW$. This proves~\eqref{C4}. If the $w_k$ are uniformly below one, two distinct $C$ actions in the previous full cycle each occupy a fixed positive fraction of elapsed time, giving nonconcentration.

For any positive rational endpoints $a,b$ the summand in~\eqref{C9}, including $g^{-l}$, can be made $a(1-u)+bu$. Choose sufficiently small rational $t_{ij}>0$ and set
\begin{equation*}
 r_{ij}=g^l a-(2+1/(2L))t_{ij},\qquad
 s_{ij}=(g^l b-2t_{ij})/2 .
\end{equation*}
Either slope is possible, subject to strict positivity at both endpoints.

\section{Exact extraction at a fixed parameter}\label{sg:extra}

The limit $\eta\to0$ allows the game to vary. To obtain a decision problem for one table we keep $\eta$ fixed and test the two cumulative payoffs at opposite ends of an $A_0$ interval. We impose three conditions on the clock, with $\rho=g^{-n}$.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item In group zero each normalized input term of the $B_0$ row in~\eqref{C9} has endpoints $2,2$. We call any group with these endpoint values a reference group.
\item Two other groups are called slow. Each uses the most recent output of the other, at index $j(k)$ among the preceding $n-1$ groups. Its equation when present is $w_k=\rho w_{k-n}+s u_{j(k)}$ with $0<s<1-\rho$. In any bounded two-sided solution their outputs vanish, by taking the supremum of the positive parts.
\item Write $v_k(u)$ for the vector in~\eqref{C8} with $T_k=1$, extended by zeros to the other groups. For rational periodic coefficients of period~$n$ require
\begin{equation*}
 (d+e)\cdot v_k(u)=h_k+\beta_k u,\qquad
 \sum_{l\ge1}g^{-l}h_{-l}+\tfrac12e_{A_0}=0.
 \tag{Z1}\label{Z1}
\end{equation*}
Only slow groups may have $\beta_k\ne0$. In a reference group the first identity is required only at $u=0$. The sum is a rational geometric series.
\end{enumerate}

\begin{theorem}\label{sg:exact}
Under these conditions and~\eqref{sg:base} one can compute a rational $\eta_*>0$ such that for each fixed $0<\eta\le\eta_*$ a confined orbit yields a two-sided clock on $I\cap J$ satisfying~\eqref{C5}--\eqref{C9} and
\begin{equation*}
 d\cdot W(t)\ge0,\qquad e\cdot W(t)\ge0\qquad(t>0).
 \tag{Z2}\label{Z2}
\end{equation*}
All $A,C$ actions occur. A $B$ missing from either support has output zero.
\end{theorem}

\subsection{A bound for both marginals}

Fix the orbit. Along a sequence $T\to\infty$ take locally uniform limits of all cumulative quantities rescaled as $T^{-1}X(Tt)$, including the integrals of every $x_i y_j$. Retain $X,Y,P,Q$ for the limits. Write $W_i$ for the limit for $x_i y_i$ on the core and $J_m$ for that for~$m$. Put
\begin{equation*}
 E(t)=t-\sum_iW_i(t),\qquad E_* =\sup_{t>0}E(t)/t .
\end{equation*}
The loss $E$ is nondecreasing. The dummy disappears in this scaling, and~\eqref{sg:fixed} gives
\begin{equation}\label{sg:budget}
 \begin{aligned}
 &0\le E(t)\le J_m(t)+P(t)+Q(t),\qquad
 \|X-W\|_1,\|Y-W\|_1\le E(t),\\
 & E_*\le 2\eta D/\min(\sigma,\Lambda/2).
 \end{aligned}
\end{equation}
All implicit constants below are computable from the clock, $d,e,\Lambda$ and the finite interval covers constructed below. They are independent of the orbit, the time scale and sufficiently small~$\eta$.

Write $H_x,H_y$ for the limits of $-\log p,-\log q$ under the same rescaling. By~\eqref{sg:ratios} and the largest-term bound for a sum of exponentials,
\begin{equation*}
 \begin{aligned}
 H_x&=\max\{0,\max_{i\in I}[(MY)_i+\eta d\cdot Y-\Lambda Q]\},\\
 H_y&=\max\{0,\max_{j\in J}[(MX)_j+\eta e\cdot X-\Lambda P]\}.
 \end{aligned}\tag{Z3}\label{Z3}
\end{equation*}
An action attains the corresponding maximum on the support of its marginal increment measure $dX_i$ or $dY_i$. A strict gap would make that probability exponentially small throughout a neighborhood. On $\supp dW_i$ both equalities hold. Integrating the original equation for $-\log p$ gives
\begin{equation*}
 |H_x-\eta d\cdot Y+\Lambda Q|
 \le \max|M_{ij}|J_m+(\eta D+\Lambda)P.
\end{equation*}
Here the diagonal entries vanish, the dummy has bounded integral and $pq\le p$. There is a symmetric estimate for $H_y$. Since $P,Q,J_m$ are individually at most $E$, for $\eta\le1$ we obtain
\begin{equation}\label{sg:score}
 \begin{aligned}
 (MW)_i&\le C E(t) &&(i\in I\cup J),\\
 |(MW)_i|&\le C E(t) &&(t\in\supp dX_i\cup\supp dY_i).
 \end{aligned}
\end{equation}
Indeed, for the second line use equality on the side in question and change its opponent's cumulative vector to $W$ at cost at most $M_0E$. We may take $C=3M_0+D+\Lambda+2$. Retaining the linear terms in~\eqref{sg:bound} and taking $\eta D<\Lambda/4$ yields
\begin{equation}\label{sg:loss}
 H_x(t)+H_y(t)\le
 \eta[d\cdot Y(t)+e\cdot X(t)]-c_0 E(t),
 \qquad c_0=\min(\sigma,\Lambda/4)>0.
\end{equation}
In particular $(d+e)\cdot W\ge(c_0/\eta-2D)E\ge0$ after a further effective reduction of~$\eta$.

These bounds complete the grid argument of Corollary~\ref{sg:support}. Let $K_0=2D/\min(\sigma,\Lambda/2)$. For every $a>0$ the path $W(at)/a$ satisfies the grid constraints at level~$N$ whenever $\eta\le1/N$ and the previous smallness conditions hold. Use grid constant $C_{\rm grid}>CK_0+K_0+M_0+1$ in place of~$C$. The mass and score errors follow from~\eqref{sg:budget} and~\eqref{sg:score}, and $W_i\le X_i$ gives nonconcentration. The score varies by at most $M_0/N$ across one step, so the left-endpoint test excludes the whole step from $\supp dW_i$. This works at every scale of the same limit.

\subsection{Locating and ordering the matched intervals}

We first describe a finite list of strict conditions on a rescaled path around time one. For an ideal path~\eqref{sg:fluid} the $A,C$ intervals occupy uniformly positive fractions of their group scale~$T_k$. For $C$ this follows from~\eqref{C8}. For a present $B$ the deficit at entry includes at least the loss on the previous group, with all coefficients strictly negative. Thus $a_k/T_k$ is bounded below, and it equals $1/2$ for an absent $B$. A reference $B$ stays strictly below zero even if it is present on only one side. The intervening groups alone contribute a deficit greater than $T_k/2$.

At a switch between groups only $C_i,A_{i+1}$ can tie for the maximum. Within a group only its three actions can tie at an internal switch. To see this, follow each score between successive active intervals. An $A$ score can recover only during the preceding $C$, and a $B$ score decreases strictly outside its group, even for an action available on only one side. In the latter case use the upper inequality in~\eqref{sg:fluid} on the union of the supports.

Enumerate consecutive closed intervals with rational endpoints in $(0,\infty)$, sharing endpoints and carrying the repeating lists of allowed actions
\begin{equation*}
 \{A_i\},\quad \{A_i,B_i,C_i\},\quad
 \{C_i\},\quad \{C_i,A_{i+1}\}.
\end{equation*}
Intersect each list with $I\cup J$ and delete reference $B$ actions. Require at least three complete groups on either side of time one. On each interval require that the best allowed score exceed every other available score outside the list by a positive rational margin. Choose the endpoints inside open $A,C$ intervals of the ideal path. Require positive increments of the corresponding coordinates on the singleton intervals. On each transition interval $[a,b]$ from $C_i$ to $A_{i+1}$ require, for a rational $\delta'>0$,
\[
 W_{C_i}(b)-W_{C_i}(a)>\delta',\qquad
 W_{A_{i+1}}(b)-W_{A_{i+1}}(a)>\delta'.
\]
These two tests will locate actual endpoints even when there are gaps with no matches. For consecutive transition intervals $[a,b],[c,d']$, with intervening group~$j$, require $b<c$ and
\[
 W_{C_j}(c)-W_{C_j}(b)
 -\frac{W_{A_j}(d')-W_{A_j}(a)}{2L}>\delta'.
\]
Narrowing the transition intervals gives this inequality by~\eqref{C5}. All margins can be chosen strictly positive.

Each such list admits tests at finitely many rational times. For the score gaps use a rational mesh and reserve an extra $2M_0$ times the mesh size, enough by Lipschitz continuity. These open conditions cover the compact family of ideal paths in the topology of local uniform convergence. Search simultaneously through finite collections of lists and grid levels divisible by all required denominators. Add the closed complement of the union to the grid test. Some finite collection covers the entire family, so for that collection the test eventually fails by compactness. An empty ideal family permits exclusion directly. There are only finitely many supports.

Apply the successful lists to $W(at)/a$ for every $a>0$. By reducing $\eta$ effectively, make twice the bound $CE$ in rescaled coordinates smaller than every score margin, using $E(at)/a\le K_0\eta t$ at the largest endpoint. By~\eqref{sg:score} no excluded action can occur in \emph{either} marginal. This is why a bound only on the support of the diagonal increments would be insufficient.

Within a group the score difference of a later action minus an earlier one increases strictly against each allowed core action of the opponent. This follows by subtracting rows of the diagonal block. The same holds for the pair at a group transition. Against a star the difference freezes. Here we compare the actual expressions in~\eqref{Z3}. On the zero set of a score difference its derivative vanishes almost everywhere, so ties cannot carry positive matched mass. Matched increments therefore occur in order, possibly skipping $B$. Between the first and last matches of an $A$ interval neither side can use a different core action. Earlier actions have fallen strictly behind after any positive matched mass, and a later action catching up would lead strictly after any further matched mass.

Read this order from the supports of $dW_i$, merging like labels across empty gaps. On overlaps the labels coincide because they are those of the actual increments. The positive increments on both sides of each transition put the last $C_i$ match and first $A_{i+1}$ match inside that transition interval. Each list extends past its center by complete groups on both sides. Applying a list centered at each positive time thus gives a locally finite two-sided order.

Let $t_k$ be the first matched time of group~$k$ and $a_k,b_k,c_k$ the matched masses in order. Define $T_k,Q_k,U_k$ as before. For an effective $C_1>1$,
\begin{equation*}
 C_1^{-1}t_k\le a_k,c_k,T_k,Q_k\le C_1t_k,
 \qquad (1+C_1^{-1})t_k\le t_{k+1}\le C_1t_k .
 \tag{Z4}\label{Z4}
\end{equation*}
The two transition tests give $a_k,c_k>\delta'$ in rescaled coordinates, and the inner and outer estimates give $Q_k>\delta'$. The ratio of successive starting times lies between $c/b$ and $d'/a$ in each list. Upper bounds follow from elapsed time. Take the worst bounds over the finite cover.

\subsection{Errors in the clock and the slow groups}

At both endpoints of a matched $A$ or $C$ interval the corresponding score is $O(E_*t_k)$ by~\eqref{sg:score}. Repeating the derivation of~\eqref{C6} and~\eqref{C7} with increments of~$W$ changes each equation by at most $2CC_1 E_*t_k$. There is no need for the two $B$ supports to agree. Write $z_k$ for the most recent $n-1$ pairs $(T,Q)$, newest first. Then
\[
 z_k=Fz_{k-1}+e_k,\qquad \|e_k\|_\infty\le
 2CC_1\max(1,\gamma+1/v)E_*t_k.
\]
Let $r,\ell$ be the positive right and left Perron vectors, with first two entries of $r$ equal to one and $\ell r=1$. Set $a_k^*=\ell z_k$, $w_k^*=z_k/a_k^*$ and $B=F/g$. By~\eqref{Z4}, $a_k^*\asymp t_k$, and
\[
 w_k^*-Bw_{k-1}^*
 =\frac{e_k-(\ell e_k)Bw_{k-1}^*}{a_k^*}\in\ker\ell.
\]
This is $O(E_*)$. On $\ker\ell$ the spectral radius of $B$ is below one. Iterating from arbitrarily far in the past and using boundedness gives
\begin{equation*}
 z_k/a_k^*=r+O(E_*),\qquad T_k/Q_k=1+O(E_*).
 \tag{Z5}\label{Z5}
\end{equation*}
For an effective convolution bound search for $N$ with $\|B^N(\mathrm{Id}-r\ell)\|_\infty<1/2$ and sum in blocks of length $N$. Comparing the third and first coordinates gives $T_{k-1}/T_k=g^{-1}+O(E_*)$. Reduce $\eta$ until this ratio is at most $q_0=(1+g^{-1})/2<1$. Telescoping the product gives
\begin{equation}\label{sg:ratio}
 |T_{k-l}/T_k-g^{-l}|\le C_2 E_*\,l q_0^{l-1}\qquad(l\ge1).
\end{equation}

Put $u_k=b_k/T_k$. The matched triple is $T_k v_k(u_k)+O(E_*T_k)$ on its group. For a slow group we claim
\begin{equation*}
 u_k\le g^{-n}u_{k-n}+s u_{j(k)}+O(E_*).
 \tag{Z6}\label{Z6}
\end{equation*}
This holds trivially if $b_k=0$. Otherwise $B_i$ is present on both sides. Its deficit at group entry is $a_k+O(E_*T_k)$, by the score at the first match of $B_i$. At the start of the previous $C_i$ interval the $B_i$ score was at most $O(E_*T_k)$, even if $B_i$ was then skipped. Hence the present deficit is at least $2Lc_{k-n}$ plus all intervening cross-group losses, up to an error $O(E_*T_k)$. Substitute as in~\eqref{C9}, using~\eqref{sg:ratio} and
\begin{equation*}
 4L c_{k-n}=T_{k-n}(4L+1-u_{k-n})+O(E_*T_k).
\end{equation*}
This gives~\eqref{Z6}. Since $s+\rho<1$, the supremum of both slow outputs is $O(E_*)$.

\subsection{Cancellation at two different times}

For $k\equiv0\bmod n$ let $\tau=t_k$ and let $\tau'$ be the last matched time of $A_0$ in this group. The only core action used on either side between these times is $A_0$. Thus $(MX)_{A_0}$ is constant. Equality in~\eqref{Z3} at both ends gives
\begin{equation*}
 H_y(\tau')-H_y(\tau)
 =\eta e\cdot[X(\tau')-X(\tau)]
 -\Lambda[P(\tau')-P(\tau)] .
\end{equation*}
Add this identity to~\eqref{sg:loss} at $\tau$. Since $H_x(\tau)+H_y(\tau')\ge0$ and $P$ is nondecreasing,
\begin{equation*}
 c_0 E(\tau)\le\eta[d\cdot Y(\tau)+e\cdot X(\tau')].
 \tag{Z7}\label{Z7}
\end{equation*}
Replacing $X,Y$ in brackets by $W$ costs $O(E_*T_k)$. Completed groups contribute $\sum_{l\ge1}T_{k-l}h_{-l}+O(E_*T_k)$ by~\eqref{Z1}, the slow output bound and geometric summability. The current group contributes $T_ke_{A_0}/2$ since $B_0$ cannot occur. By~\eqref{sg:ratio} the bracket is
\begin{equation*}
 T_k\left(\sum_{l\ge1}g^{-l}h_{-l}+\tfrac12e_{A_0}\right)
 +O(E_*T_k)=O(E_*T_k).
\end{equation*}
Hence $E(t_k)\le C_3\eta E_*t_k$. From any time to the next group zero the ratio of times is at most $C_1^n$. Monotonicity gives $E_*\le C_1^n C_3\eta E_*$. All bounds use finite rational margins, finite matrix products and geometric sums, so we can effectively force the coefficient below one.

It follows that $E_*=0$, $X=Y=W$ and $P=Q=0$. Equation~\eqref{sg:score} gives the exact score conditions, and the integrated identities give $H_x=\eta d\cdot W$, $H_y=\eta e\cdot W$. Both are nonnegative. The clock on $I\cap J$ now satisfies the exact recurrences, proving Theorem~\ref{sg:exact}.

\section{From machines to bounded two-sided sequences}\label{pr:sec}

A deterministic machine has a finite state set, a finite alphabet and a partial transition rule. Its head is at the origin in relative tape coordinates. It is \emph{immortal} if some state and some tape allow an infinite run. The reduction in~\cite[Theorem~8.13]{Oll} takes an empty-input machine to one that is immortal precisely when the original machine fails to halt. Runs of arbitrary finite length suffice for immortality. Indeed, center runs of length $2m$ at time zero and take a diagonal limit on finite windows of states and tape symbols. Each transition uses only a finite window, so this gives a two-sided run. Conversely such a run has an infinite forward tail. For convenience add a disjoint transition leading immediately to a halting state, ensuring a nonempty list of branches.

\subsection{A real encoding with a branch inverse}

Write $\pos{u}=\max(u,0)$. An affine test has the form $a(x)\ge h$, and a gap test has the form $|a(x)|\ge h$, for a rational affine form $a$ and rational $h>0$. A finite union of disjoint bounded closed intervals with rational endpoints can be specified by two endpoint tests and a gap test for each open gap. Translate both sides of an endpoint test to make its threshold positive.

\begin{lemma}\label{pr:code}
From the machine one can construct a compact set $D\subset\R^4$ and globally Lipschitz maps $F,J:\R^4\to\R^4$ with the following properties.
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item Finitely many affine and gap tests define $D$. Each component of either map is rational affine plus a rational linear combination of positive parts of rational affine forms.
\item $J(F(x))=x$ on $D$. The break hyperplanes for $F$ stay a positive distance from $D$, and those for $J$ stay a positive distance from $F(D)$, with effective rational lower bounds.
\item A two-sided orbit $x_{j+1}=F(x_j)$ in $D$ exists exactly for an immortal machine. In that case one can satisfy all tests with uniform strict margins.
\end{enumerate}
\end{lemma}
\begin{proof}
The coordinates are a state, a left stack, a right stack beginning at the scanned cell, and a history stack. Use positive integer codes bounded by $m$ for states, symbols and legal branches. Each branch specifies a state and both top symbols. Encode a stack by $s=d_0+d_1/b+d_2/b^2+\cdots$. Pushing $d$ gives $d+s/b$ and popping gives $b(s-d)$. For stacks $l,r$ with tops $a,d$ and written symbol $d'$, the updates for right, stationary and left moves are respectively
\[
 (d'+l/b,b(r-d)),\qquad(l,r-d+d'),\qquad
 (b(l-a),a+(r-d+d')/b).
\]
Translate the state by the change of code and push the branch number onto the history. Each branch is an invertible affine map.

Project the first three coordinates by $\pi$ with coefficients $1,m+1,(m+1)^2$. Distinct readouts have distinct integer centers. Take rational $\delta>0$ with $(1+(m+1)+(m+1)^2)\delta<1/20$ and an integer $b$ with $(m+2)/(b-1)<\delta/4$. Restrict the first three coordinates to closed $\delta$-neighborhoods of their codes, the history to $[-1,m+1]$ and $\pi$ to closed $1/10$-neighborhoods of legal centers. This defines $D$. On $F(D)$ the history coordinate is within $\delta/4$ of the branch number.

For each output component choose continuous rational piecewise affine functions $H_r$ of one variable whose slopes on the $1/4$-neighborhoods of the centers equal the prescribed coefficients of input $x_r$. Use constant slopes in the gaps. For small rational $\tau>0$ both arguments in
\[
 \tau^{-1}\big(H_r(\pi(x)+\tau x_r)-H_r(\pi(x))\big)
\]
lie strictly inside the same band for $x\in D$. The expression therefore supplies the desired coefficient times $x_r$. Sum these terms and add a piecewise affine function constant on each band for the intercept. Use the history coordinate in place of $\pi$ on a rational bounding box for $F(D)$ to construct the inverse branches. A univariate piecewise affine function is its initial affine part plus the sum of its slope jumps times positive parts. All choices and margins are effective.

A genuine two-sided run uses its entire past for the history and has strict margins. Conversely take a forward tail of a real orbit in $D$. Each push gives the prescribed new top and the matching pop restores the old real number exactly. This also holds for the intermediate value $r-d+d'$ on a left move, whose distance from $d'$ is at most $\delta$. Assign each initial stack symbol when first exposed. Any later exposure without an intervening rewrite gives the same symbol by cancellation of push-pop pairs. Fill unread positions arbitrarily. The state translation preserves the offset from its code, so the resulting tape and state give a genuine infinite run.
\end{proof}

\subsection{Alternating vector updates}

Write $G=g^n$, $\rho=G^{-1}$. In each cycle we update the real vector register $y$ first and then $x$ by
\begin{equation}\label{pr:xy}
 \begin{aligned}
 y_j&=\rho y_{j-1}+ F(x_{j-1})-\rho x_{j-1},\\
 x_j&=\rho x_{j-1}+y_j-\rho J(y_j).
 \end{aligned}
\end{equation}
Require $x_j\in D$ for every $j\in\Z$. Since $J(F(x_{j-1}))=x_{j-1}$,
\begin{equation*}
 \|x_j-y_j\|\le\rho^2\operatorname{Lip}(J)\,\|x_{j-1}-y_{j-1}\|.
\end{equation*}
Choose $g$ so the factor is below $1/2$. Iteration from the past gives $x_j=y_j$ for bounded two-sided solutions. Conversely the machine orbit in both registers solves~\eqref{pr:xy}.

\subsection{Sequential updates with missing actions}

One position per group is updated once per cycle. Let $w^-$ denote its value one cycle ago and $u_j$ the most recent output of each other position. A present position obeys
\begin{equation}\label{pr:aff}
 w=\rho w^-+b+\sum_j\alpha_j u_j,\qquad u=[w]_+ .
\end{equation}
An absent position always outputs zero. A unit consists of a single position or an adjacent pair followed immediately by an independent copy of that single position or pair. The copy uses the same affine inputs, with its own history, and never reads the original. Require the original sum of outputs to be at least $h>0$ and the copy sum to equal it. Only original outputs feed subsequent calculations. Section~\ref{gd:sec} implements these requirements.

\begin{lemma}\label{pr:circuit}
One can construct finitely many units for which a bounded two-sided solution passing all tests exists exactly when the machine is immortal, even allowing each position to be absent independently. For an immortal machine there is a solution with every position present in which all lower bounds hold with uniform strict margins and the values $w<1$ stay uniformly away from zero and one. The rules can be chosen to satisfy
\begin{equation*}
 b+\sum_j\max(\alpha_j,0)<1-(4L+1)\rho.
 \tag{P1}\label{P1}
\end{equation*}
\end{lemma}
\begin{proof}
Assign even an absent position a virtual value $w$ from the actual inputs using the linear recurrence, keeping its output zero. Given bounded inputs the unique bounded two-sided value is the geometric sum over the past. Thus identical rules with identical inputs give the same virtual values. Opposite affine inputs give opposite values. For such a pair the positive lower test forces the positive member to be present, so the two outputs are precisely $\pos{w},\pos{-w}$. A single position passing a positive lower test likewise outputs its true value.

\paragraph{Encoding affine features.}
Initially allow unrestricted coefficients. A first batch represents affine features of $y$ and reads the old $x$ batch. A second represents features of $x$ and reads the new $y$ batch. Include coordinates shifted by large positive constants, all affine arguments needed for the positive parts in the maps, and the tests on $D$. Use single positions for shifted coordinates and affine tests. Use opposite pairs for gap tests and positive-part arguments, with positive thresholds below the strict margins in Lemma~\ref{pr:code} for the latter.

For each feature $a(v)=a_0+a_1v$ prescribe affine input $(1-\rho)a_0+a_1R$, where $R$ is the appropriate line of~\eqref{pr:xy} without its own history term, evaluated formally from the opposite batch. Decode $v$ by subtracting the shifts from coordinate outputs. Their positive tests give $v=\rho v^-+R$ even before identifying $R$. The difference of any virtual feature value from $a(v)$ then contracts by $\rho$ per cycle, hence vanishes. The tests now give all the intended positive parts, so the formal $R$ is correct and $x\in D$.

\paragraph{Controlling positive coefficients.}
Scale all values, outputs and thresholds by a small rational $\sigma_0>0$. This scales the affine constants and preserves slopes. For each original unit reserve a second realization of the whole unit later in its batch. Between the two realizations insert a forced positive single unit $V$ for each original output $U$. Denote the corresponding later output by $\widehat U$. Both realizations read only the opposite batch. Set
\begin{equation*}
 w_V=\rho w_V^-+(1-\rho)B_*-U+\rho\widehat U^- .
 \tag{P2}\label{P2}
\end{equation*}
Here $B_*=\sigma_0 B'$ with $B'$ at least two above any unscaled output on genuine orbits. Require $V\ge\sigma_0$. Both $V$ and its test copy read the previous $\widehat U$ because the second realization comes later. In every original rule and all its copies and later realizations, replace each $\alpha U$ with $\alpha>0$ by $\alpha B_*-\alpha V$. Leave~\eqref{P2} unchanged.

We must prove $V=B_*-U$ even with absences. At this stage the two members of a pair might both have positive virtual values. Let $\Delta$ be the supremum of $|U-\widehat U|$ over outputs and cycles. Since $V=w_V$, the error $Z_U=V-B_*+U$ satisfies
\begin{equation*}
 Z_U=\rho Z_U^-+\rho(\widehat U^--U^-),\qquad
 \sup_U\|Z_U\|_\infty\le \rho\Delta/(1-\rho).
\end{equation*}
Bound the sum of absolute slopes in each original paired row by $A_*$. In the sum $S$ of the two virtual values, each former slope $\alpha$ now leaves $-|\alpha|Z_U$ in the affine input. Hence
\begin{equation*}
 \|S\|_\infty\le A_*\rho\Delta/(1-\rho)^2 .
\end{equation*}
A tested single position agrees with its later realization. In a pair the virtual values agree member by member between realizations. If at most one is positive, both tests force that value to be output. If both are positive, any discrepancy is at most their sum. Thus
\begin{equation*}
 \Delta\le A_*\rho\Delta/(1-\rho)^2 .
\end{equation*}
Choose $g$ so the factor is below one. Now $\Delta=0$ and all $Z_U=0$, recovering the unrestricted equations and the preceding argument. Conversely a genuine orbit uses identical realizations and $V=B_*-U$.

Fix $L=2$. Reserve all units before choosing $g$. For $0\le\rho\le1/8$ all unscaled constants and slopes have uniform rational bounds. Boxes enclosing $D,F(D)$ suffice to choose $B'$ and bound the features. First choose $\sigma_0$ so genuine outputs, thresholds and absolute values of the new constants are below $1/4$. Then increase the integer $g$ to meet both contraction bounds, the clock constraints and $(4L+1)\rho<1/4$. The only positive slope left is $\rho$ in~\eqref{P2}, giving~\eqref{P1}. To realize a rule choose $a_j>\max(\alpha_j,0)$ summing to $1-(4L+1)\rho-b$, distributing the surplus equally over all other positions including unused ones. Use endpoints $a_j,a_j-\alpha_j$ in~\eqref{C9}. They are strictly positive as required.
\end{proof}

\section{Testing every position with two cumulative payoffs}\label{gd:sec}

Place a reference group before each unit, starting with group zero. Its $B$ row has both endpoints equal to two in every term of~\eqref{C9}, so its bounded two-sided value is strictly negative when present. Each position, including each test copy, occupies one group. Append two slow groups $1',2'$ before returning to zero. This fixes $n$ before the final choice of $g$. Add an unused constant positive unit if needed to ensure $n\ge5$. Equal endpoints encode an unused input, with the constant included in the intercept. Write the slow equations by cycle~$j$ as
\begin{equation}\label{gd:slow}
 w_{1',j}=\rho w_{1',j-1}+\tfrac12 u_{2',j-1},\qquad
 w_{2',j}=\rho w_{2',j-1}+\tfrac12 u_{1',j}.
\end{equation}
They satisfy~\eqref{P1}. No ordinary unit reads them. They vanish on bounded two-sided solutions but yield growing margins in unnormalized time on a forward tail.

\subsection{Coefficients of the two tests}

For group~$i$ multiply the three entries of a test vector by $g^i$ and denote the result by $(z_A,z_B,z_C)$. Its contribution in cycle~$j$, divided by $c_*G^j$, is
\begin{equation*}
 z_A(1-u)/2+z_B u+z_C(1+(1-u)/(4L)).
\end{equation*}
To obtain $B+Su$ set
\begin{equation}\label{gd:coef}
 (z_A,z_B,z_C)=\big(2B-(2+1/(2L))t,\ B+S-t,\ t\big).
\end{equation}
All triples below use this convention, so divide by $g^i$ before writing them into the game.

For a unit let $P,P'$ now denote the original and copy sums, with threshold $0<h<1/4$. Use $t_d=-6,t_e=4$. The remaining parameters are
\[
\begin{array}{c|cc|cc}
 &B_d&S_d&B_e&S_e\\\hline
 \text{original}&-(1+h)\text{ on the last only}&1&0&-1\\
 \text{copy}&h\text{ on the first only}&-1&0&1
\end{array}
\]
All unspecified intercepts are zero. Originals contribute $P-h-1$ to $d$ and copies contribute $h-P'$. The unit contributes $-1$ to $d+e$, and each group's contribution to this sum is independent of its output.

For reference groups let $H_i=100$ except $H_0=100/G$. Take
\begin{equation*}
 z^d=(4,1,-1/(1+1/(4L))),\qquad
 z^e=(-2H_i,-1,100/(1+1/(4L))).
\end{equation*}
Since $u=0$, the contributions are $(2,-H_i)$ on $A$ and $(-1,100)$ on $C$. For slow groups use $B=0,S=1$ for both vectors in~\eqref{gd:coef}, again with $t_d=-6,t_e=4$. Each contributes $u$ to each test. In every group $d_A,d_B>0,d_C<0$ and $e_A,e_B<0,e_C>0$, as required by~\eqref{sg:base}.

\begin{lemma}\label{gd:tests}
These choices satisfy~\eqref{Z1}. On a complete two-sided clock, nonnegativity of \mbox{$d\cdot W$} and \mbox{$e\cdot W$} at all times is equivalent to
\begin{equation*}
 P\ge h,\qquad P=P'
\end{equation*}
for every unit in every cycle, with the slow outputs zero.
\end{lemma}
\begin{proof}
Slow and reference outputs vanish. A reference group and its unit contribute $100-H_i$ to the normalized sum. Thus the cumulative sum at the start of cycle~$j$, divided by $c_*G^j$, is
\begin{equation*}
 \sum_{\ell\ge1}G^{-\ell}(100-100/G)=100/G.
\end{equation*}
This proves the cancellation in~\eqref{Z1}, since $e_{A_0}/2=-100/G$. The groupwise affine identities follow from the construction, with the factor $g^{-i}$ restored. At the start of any reference group the normalized sum is $H_i$. For the endpoints $\tau,\tau'$ of its $A$ interval,
\begin{equation*}
 d\cdot W(\tau)+e\cdot W(\tau')=0 .
\end{equation*}
Nonnegativity forces both terms to vanish. The normalized pair at reference exit is then $(1,100)$. Its first coordinate is $P-h$ after the originals and $P-P'$ after the copies. It must vanish at the next reference entry, since any intervening slow groups contribute zero. Rescaling across a cycle boundary preserves zero.

Conversely, if all tests pass, the net first contribution from each reference group and unit is zero, so the first cumulative value vanishes at every reference entry. Both tests stay nonnegative in the reference group. Inside the unit the first increases on $A,B$ and decreases on $C$, so it suffices to check group endpoints. Before the last original position the endpoint values are nondecreasing. At that position the value drops to $P-h$. After each copy the value is $P$ minus the copy outputs processed so far. The second test starts at $100$, loses less than $10$ on $A,B$ combined in each of at most four groups, and ends at $100$. The same endpoint and loss bounds apply in the two slow groups.
\end{proof}

\subsection{Strict margins on a forward tail}

Let $\lambda$ be the Perron root and $r$ a positive right eigenvector of
\begin{equation*}
 \mathcal S=\begin{pmatrix}\rho&1/2\\ \rho/2&\rho+1/4\end{pmatrix}.
\end{equation*}
Normalize $\|r\|_\infty=1$. Positivity and the row sums give $\rho<\lambda<1$. On an actual two-sided run keep all ordinary units fixed, and for $j\ge0$ replace the slow values by
\begin{equation*}
 (u_{1',j},u_{2',j})^{\mathsf T}=\tfrac18\lambda^j r .
\end{equation*}
Set $w=u$ on both. Cycle zero supplies the seed and~\eqref{gd:slow} holds for $j\ge1$. Put
\begin{equation*}
 \alpha=\frac{\log(G\lambda)}{\log G}\in(0,1).
\end{equation*}
Take $c_*=1$. Both slow $B$ durations are bounded below by a positive multiple of $G^{\alpha j}$. Lemma~\ref{pr:circuit} gives strict margins for ordinary units. Omit reference $B$ actions from the common support. Thus for every present $B$ row,
\begin{equation*}
 T_k\min(|w_k|,1-w_k)\ \ge\ c G^{\alpha j}.
\end{equation*}

Start the integrals at their values at cycle zero on the two-sided path with zero slow outputs. Recompute all durations by~\eqref{C8}, preserving $T_k,Q_k$. The two slow groups in cycle~$j$ add $a(G\lambda)^j$ to each cumulative payoff, with $a=(r_1+r_2)/8$. These increments persist through all later ordinary groups when compared at the same position within a group. Within a slow group the first minimum is at an endpoint and the net contribution is nonnegative. The second test enters the slow pair with $100G^j$ in addition to previous increments and loses at most $20G^j$. Hence throughout cycle $j\ge1$,
\begin{equation*}
 \min(d\cdot W(t),e\cdot W(t))\ \ge\ c'G^{\alpha j}
\end{equation*}
with $c'=a/(G\lambda)$, using just the preceding cycle's increment. A fixed change in the initial integrals is harmless after decreasing the constant and dropping finitely many cycles.

\section{Lifting a switching path to a backward orbit}\label{ctl:shadowsec}

Smoothing a single transverse switch costs a bounded error in the scores. An expanding direction can amplify such errors over infinitely many switches. We select a regular point for a matrix product on the space of itineraries and solve simultaneously for corrections at all cycle boundaries.

\begin{theorem}\label{ctl:shadow}
Let $J$ be a common core support containing all $A_i,C_i$. Let $\Omega$ be a nonempty compact two-sided subshift with alphabet $2^{J\cap\{B_0,\ldots,B_{n-1}\}}$. Each letter records the $B$ actions visited in one cycle. Suppose there is $0<\alpha\le1$ such that every word has a forward tail realized as follows.

For all sufficiently late groups, use~\eqref{C5} and~\eqref{C8} with $T_k=Q_k=g^k$. Present $B$ rows obey~\eqref{C9}, with $u_k=\pos{w_k}$ and $w_k>0$ exactly for visits. Absent rows have output zero. Let $W$ integrate the successive coordinate velocities, with fixed initial constants. For some $\nu>0$ and all sufficiently late cycles~$j$, $jn\le k<(j+1)n$, $i=k\bmod n$, require
\begin{equation}\label{ctl:margin}
 \begin{aligned}
 T_k \min\{|w_k|,1-w_k\}&\ge\nu G^{\alpha j}
     &&\text{if }B_i\text{ is present},\\
 d\cdot W(t),\ e\cdot W(t)&\ge\nu G^{\alpha j}
     &&\text{throughout the cycle}.
 \end{aligned}
\end{equation}
The constant $\nu$ and starting cycle may depend on the word.

Then for every fixed $\eta>0$ the game of Section~\ref{sg:sec} has a true backward orbit with $0<p,q\le C\exp(-\kappa t^\alpha)$ for some $C,\kappa>0$. Consequently $\{pq=0\}$ is Lyapunov unstable.
\end{theorem}

The alphabet records the order alone. In particular both slow actions can be marked as visited in every letter, although their normalized durations tend to zero along the realized tail.

\subsection{Fixed-time maps for successive switches}

Restrict $M$ to $J\times J$ and all vectors accordingly. In the whole score space $\R^J$ write
\begin{equation*}
 \sigma_i(s)=\frac{e^{s_i}}{\sum_{l\in J}e^{s_l}},\qquad
 m_i=M\mathbf e_i .
\end{equation*}
On a sufficiently late tail choose a constant vector $s_0$ so that the ideal scores $s^*=MW+s_0$ have maximum zero and a unique winner on each open segment. The constants are independent from row to row. Set each $C,A$ score to zero at its first sufficiently late activation. Equations~\eqref{C6} and~\eqref{C7} give the subsequent equalities. For a present $B_i$ prescribe $-T_k(1-w_k)/2$ at a sufficiently late entry to group~$i$. Equation~\eqref{C9} propagates this value. Discard a finite prefix so all prescriptions hold together.

During $A_i$, when $B_i$ is present, the $B_i,C_i$ scores rise from $-T_k(1-w_k)/2,-T_k$ at rates one and two. For $w_k>0$ the remaining deficit of $C_i$ at the first switch is $T_kw_k$, precisely the $B_i$ duration. For $w_k<0$ the deficit of $B_i$ when $C_i$ starts is $T_k|w_k|/2$. Only $A_{i+1}$ can catch up during $C_i$. All other scores decrease strictly outside their recovery intervals when inactive. Thus exactly two actions tie at each switch. Independent constants avoid any need to prescribe a switching history down to time zero.

We compare this motion with the smooth equation
\begin{equation}\label{ctl:smooth}
 s'=M\sigma(s).
\end{equation}
The piecewise equation advances along $m_i$ for the current winner~$i$, also from nearby scores whose maximum may differ from zero. Let $t_j$ be the midpoint of $A_0$ in cycle~$j$, $I_j=[t_j,t_{j+1}]$ and $R_j=G^{\alpha j}$. Both $t_j$ and $|I_j|$ are comparable to $G^j$. There are boundedly many switches in $I_j$, separated from each other and the endpoints by at least $cR_j$. At switches all other scores trail by at least $cR_j$, and the endpoint winners have the same margin, decreasing $c$ if necessary. Indeed,~\eqref{ctl:margin} bounds all positive durations from below by this order. On a decreasing part of an inactive score at least a full or half segment has elapsed since departure, and on a rising part at least that much remains until activation. For an unvisited $B_i$ use the explicit deficit above. Adjacent $R_j$ have fixed ratio.

At a switch $i\to l$ let $h=\mathbf e_l-\mathbf e_i$. Then
\begin{equation*}
 h^{\mathsf T}m_i=M_{li}=:a>0,\qquad
 h^{\mathsf T}m_l=-M_{il}=:b>0 .
\end{equation*}
Both velocities cross $h^{\mathsf T}s=0$ in the same direction. A preceding score displacement $v$ shifts the crossing time by $-h^{\mathsf T}v/a$. Substituting into the two constant-velocity segments gives the exact fixed-time displacement matrix
\begin{equation*}
 D_{li}=\mathrm{Id}+
 \frac{(m_l-m_i)h^{\mathsf T}}{a},
 \qquad \det D_{li}=b/a>0.
\end{equation*}
There is a $\delta>0$ such that for $\|v\|\le\delta R_j$ the piecewise path from $s^*(t_j)+v$ retains its order and uniform margins up to a fixed factor. Indeed, each time shift and score displacement is $O(\|v\|)$ by induction over a bounded number of transverse switches. Its endpoint is
\begin{equation*}
 s^*(t_{j+1})+P_j v .
\end{equation*}
Here $P_j$ is the product in order of application, from $A_0$ through the switch back into $A_0$. It depends only on letter $j$, giving a continuous finite-valued invertible matrix cocycle on~$\Omega$.

\subsection{The smoothing error during one cycle}

Let $\Phi$ be the flow of~\eqref{ctl:smooth}. For all sufficiently large $j$ and $\|v\|\le\delta R_j$,
\begin{equation}\label{ctl:err}
 \Phi_{|I_j|}(s^*(t_j)+v)=s^*(t_{j+1})+P_jv+E_j(v),
 \qquad \|E_j(v)\|\le C,
\end{equation}
where $E_j$ is continuous. More precisely, for the piecewise winner $i_v(t)$ and smooth solution $s(t)$ with that same starting score,
\begin{equation}\label{ctl:area}
 \int_{I_j}\|\sigma(s(t))-\mathbf e_{i_v(t)}\|_1\,dt\le C .
\end{equation}

Around the perturbed switching times take disjoint intervals of half-width $c_1R_j$ with $c_1>0$ small. Elsewhere the leading gap is at least $c_2R_j$ by linearity and transversality. If the scores agree up to $O(1)$ at entry, the velocity error is $O(e^{-c_2R_j/2})$ as long as their difference stays below $c_2R_j/4$ in maximum norm. Since $|I_j|e^{-c_2R_j/2}\to0$, a first-exit argument keeps the difference bounded and the integral of the probability error tends to zero on these pieces.

In a switching interval all but $i,l$ trail by at least $c_3R_j$ also for the smooth solution. Choose $c_1$ small compared with the third-score margin divided by the uniform velocity bound, using the bounded entry error. For $D=h^{\mathsf T}s$ we have
\begin{equation*}
 D'=a\sigma_i(s)+b\sigma_l(s)+O(e^{-c_3R_j})
 \ge \tfrac12\min(a,b).
\end{equation*}
Before $D$ reaches zero, $\sigma_l\le e^D$ has bounded integral by this derivative bound. Thus $D$ equals its entry value plus $a$ times elapsed time up to $O(1)$. It crosses zero within $O(1)$ of the piecewise crossing. Afterwards $\sigma_i\le e^{-D}$ likewise has bounded integral. This bounds both the contribution to~\eqref{ctl:area} and the exit score error. Induction from identical initial data proves~\eqref{ctl:area}. Integrating the score equation gives~\eqref{ctl:err}.

\subsection{Correcting the errors at a regular word}

Choose an ergodic shift-invariant probability on $\Omega$ by compactness, orbit averaging and ergodic decomposition. Define the matrices for any finite prefix directly from its letters. Both $P_j$ and $P_j^{-1}$ are uniformly bounded. Choose a regular word for the multiplicative ergodic theorem and only then realize its tail. No measurable choice of realizations is needed.

In dimension $m=|J|$ choose an invertible matrix $V_0$ whose columns form a basis adapted to the Oseledets filtration. With $V_{j+1}=P_jV_j$ and finite exponents $\chi_l$ repeated with multiplicity,
\begin{equation*}
 \lim_{j\to\infty}j^{-1}\log\|V_j\mathbf e_l\|=\chi_l,
 \qquad
 \lim_{j\to\infty}j^{-1}\log|\det V_j|=\sum_l\chi_l .
\end{equation*}
The second equality uses the top exterior power~\cite[Theorem~2.2.6 and Section~3.1.1]{Filip}. The cofactor formula gives for every $\eps>0$
\begin{equation}\label{ctl:cofactor}
 \|V_j\mathbf e_l\|\le C_\varepsilon e^{(\chi_l+\varepsilon)j},
 \qquad
 \|\mathbf e_l^{\mathsf T}V_j^{-1}\|\le C_\varepsilon e^{(-\chi_l+\varepsilon)j}.
\end{equation}
Indeed one may first allow errors below $\eps/(2m)$ in the two limits.

Take $0<3\eps<\alpha\log G$, with $\eps$ below every strictly positive exponent. For $j_0$ sufficiently large and any $N>j_0$ seek a solution of
\begin{equation*}
 v_{j+1}=P_jv_j+E_j(v_j)\qquad(j_0\le j<N).
\end{equation*}
For a candidate sequence put $f_{l,k}=\mathbf e_l^{\mathsf T}V_{k+1}^{-1}E_k(v_k)$ and define
\[
 \widetilde v_j=\sum_l V_j\mathbf e_l
 \begin{cases}
 \displaystyle\sum_{k=j_0}^{j-1} f_{l,k},&\chi_l\le0,\\[3pt]
 \displaystyle-\sum_{k=j}^{N-1} f_{l,k},&\chi_l>0 .
 \end{cases}
\]
Empty sums are zero. By~\eqref{ctl:err} and~\eqref{ctl:cofactor} each inner sum has magnitude at most $C e^{(-\chi_l+\eps)j}$, using a forward geometric sum for nonpositive exponents and an infinite tail bound for positive ones. Thus $\|\widetilde v_j\|\le C_*e^{2\eps j}$ uniformly in $N,j_0$. Choose $j_0$ so these radii are at most $\delta R_j$ thereafter. The continuous map preserves the finite product of closed balls of these radii. Brouwer's theorem gives a fixed point. Comparing successive equations gives the desired recurrence. Letting $N\to\infty$ and extracting a diagonal subsequence gives a solution for all $j\ge j_0$.

Start the smooth solution at $s^*(t_{j_0})+v_{j_0}$ and put $t_*=t_{j_0}$. Then
\begin{equation}\label{ctl:track}
 \begin{gathered}
 s(t)=MW(t)+o(t^\alpha),\qquad
 \int_{t_*}^t\sigma(s(u))\,du=W(t)+o(t^\alpha),\\
 \int_{t_*}^t(1-\max_i\sigma_i(s(u)))\,du=O(1+\log t).
 \end{gathered}
\end{equation}
For the first two estimates sum the errors $O(1+e^{2\eps j})$ including switch displacements, using $e^{2\eps}<G^\alpha$. Fixed initial constants contribute bounded terms. For the last estimate compare directly with the perturbed piecewise winner in~\eqref{ctl:area}. This costs only $O(1)$ per cycle.

\subsection{Restoring positive star probabilities}

Set $x_o=0$ and restrict both core supports to~$J$. Put
\begin{equation*}
 r_i=\log(x_i/p),\quad z_i=\log(y_i/q),\quad
 \psi(v)=(1+\textstyle\sum_i e^{v_i})^{-1}.
\end{equation*}
Then $p=\psi(r),q=\psi(z)$, with conditional core distributions $\sigma(r),\sigma(z)$. Writing $L_*=\Lambda$, the exact reverse equations are
\begin{equation}\label{ctl:true}
 \begin{aligned}
 r'&=(1-q)(M+\eta\mathbf1d^{\mathsf T})\sigma(z)-L_*q\mathbf1,\\
 z'&=(1-p)(M+\eta\mathbf1e^{\mathsf T})\sigma(r)-L_*p\mathbf1 .
 \end{aligned}
\end{equation}
Write $F$ for the right side and put
\[
 Y(t)=\int_{t_*}^t\sigma(s(u))\,du,\qquad H^0=(r^0,z^0),
\]
\[
 r^0=s+\eta(d\cdot Y)\mathbf1,\qquad z^0=s+\eta(e\cdot Y)\mathbf1.
\]
A common shift leaves the normalized exponentials unchanged. Thus $H^0$ solves the equations obtained by setting $p,q$ to zero on the right of~\eqref{ctl:true}. Since $\max_i(MW)_i=O(1)$, the strict margins and~\eqref{ctl:track} give, for some $\kappa>0$ and all late times,
\begin{equation*}
 \min(\max_i r_i^0(t),\max_i z_i^0(t))\ge 2\kappa t^\alpha,
 \qquad
 \|(H^0)'(t)-F(H^0(t))\|\le C e^{-2\kappa t^\alpha}.
\end{equation*}

On the closed unit ball about $H^0(t)$ in maximum norm a Lipschitz bound for~$F$ is
\begin{equation*}
 B(t)=C\big(1-\max_i\sigma_i(s(t))+e^{-2\kappa t^\alpha}\big).
\end{equation*}
Indeed $\|D\sigma(v)\|_\infty\le2(1-\max_i\sigma_i(v))$ and $\|D\psi(v)\|_1\le\psi(v)$. Perturbing each score by at most one multiplies the mass outside the former winning coordinate by at most $e^2$ and $\psi$ by at most $e$. Hence by~\eqref{ctl:track}, for fixed large $t_0$,
\begin{equation*}
 \int_{t_0}^u B(t)\,dt\le C_0+C_1\log(1+u)\qquad(u\ge t_0).
\end{equation*}
Backward amplification is therefore at most polynomial.

Solve~\eqref{ctl:true} with terminal value $H_T(T)=H^0(T)$. As long as the solution stays in the indicated balls back to $t\ge t_0$, backward Gronwall gives
\begin{equation*}
 \|H_T(t)-H^0(t)\|
 \le \int_t^T C e^{-2\kappa u^\alpha}
       \exp\!\left(\int_t^u B(v)\,dv\right)du
 \le C' e^{-\kappa t^\alpha}.
\end{equation*}
Fix $t_1\ge t_0$ so the final bound stays below $1/2$. A first-exit argument gives the estimate on $[t_1,T]$ for every $T\ge t_1$. Extract a converging subsequence of $H_T(t_1)$ as $T\to\infty$. Continuous dependence gives a true orbit with the same bound. Shifting the origin to $t_1$ gives $0<p,q\le C e^{-\kappa t^\alpha}$. Forward trajectories from these points arbitrarily close to $K$ return to one fixed exterior point. This proves Theorem~\ref{ctl:shadow}.

\section{Proof of the reduction}\label{end:sec}

\begin{lemma}\label{end:point}
For the tables of Section~\ref{sg:sec} one can effectively reduce $\eta>0$ so that every point except $(*,*)$ approaches $K$ in forward time and there is no local source.
\end{lemma}
\begin{proof}
For nonempty core subsets $I,J$ there cannot simultaneously exist $\xi\in\Delta(I),\zeta\in\Delta(J)$ with
\begin{equation}\label{end:feas}
 (M\zeta)_i+\eta d\cdot\zeta\ge0\ (i\in I),\qquad
 (M\xi)_j+\eta e\cdot\xi\ge0\ (j\in J).
\end{equation}
Indeed, extend by zeros and weight the two systems by $\xi,\zeta$ respectively. Adding gives $\sigma(1-\xi\cdot\zeta)\le2\eta D$. Put $\omega=2\eta D/\sigma$ and take $\xi_l$ maximal. Then $\xi_l\ge1-\omega$ and $\zeta_l\ge1-2\omega$ since $\xi\cdot\zeta\le\zeta_l+1-\xi_l$. Impose $\omega<1/4$ and $4\omega M_0+\eta D<\mu/2$. Thus $l\in I\cap J$, and each $i\in(I\cup J)\setminus\{l\}$ must satisfy $M_{il}>0$ or its inequality fails. Hence $M_{li}<0$. If $d_l<0$, row $l$ has strictly negative reverse payoff against every column in $J$, a contradiction. If $e_l<0$ use column~$l$ instead.

Consider a forward orbit with $pq>0$. If $x_o>0$, the ratio $x_o/p$ grows exponentially, giving $p\to0$. Take $x_o=0$. If one side uses only its star, any core action present on the other side grows exponentially relative to that side's star. Otherwise let $I,J$ be the actual core supports. The two systems in~\eqref{end:feas} involve separate distributions. If the first is infeasible, compactness and finite minimax give $\theta\in\Delta(I)$ with strictly negative reverse payoff against each pure column of $J$. Its payoff against the star is also strictly negative. Thus $\sum_{i\in I}\theta_i\log(x_i/p)$ grows in forward time at a rate bounded below by a positive constant, forcing $p\to0$. Infeasibility of the second system similarly forces $q\to0$.

Any face extending outside $K$ permits both stars. In a reverse Nash equilibrium on that face lying in $K$, the dummy cannot be used. Either side using only the star would force the other to do so too. Hence each side has core support with payoff at least zero. Conditioning on the two core supports and removing strictly negative contributions against stars gives~\eqref{end:feas}, a contradiction even without quasi-strictness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Given $\mathcal T$, construct the rational encoding in Lemma~\ref{pr:code}, the units in Lemma~\ref{pr:circuit} and the final order in Section~\ref{gd:sec}. Choose $g$ satisfying the clock, contraction and coefficient inequalities. Equations~\eqref{C1}, \eqref{C2} and~\eqref{C9} give $M$. Use the test vectors of Section~\ref{gd:sec}. After choosing $\Lambda$, take a fixed rational $\eta>0$ within the effective bounds of Theorem~\ref{sg:exact} and Lemma~\ref{end:point}. Output $(-R,-S)$ of size $(3n+2)\times(3n+1)$. No step tests immortality. Lemmas~\ref{sg:pure} and~\ref{end:point} give the graph and pointwise conclusions.

If $K$ fails to attract, apply Lemma~\ref{pre:back} to the compact neighborhood $\{pq\le1/4\}$. A backward orbit outside $K$ stays there. Theorem~\ref{sg:exact} yields a two-sided clock satisfying~\eqref{Z2}. Use the intersection of the core supports. A $B$ action present on just one side carries no matched mass and is treated as absent. Lemma~\ref{gd:tests} forces every unit to pass in every cycle, so Lemma~\ref{pr:circuit} gives immortality. Thus mortality implies attraction, and Lemma~\ref{pre:face} gives minimality.

Conversely, for an immortal machine take the space of all legal two-sided runs with the head at the origin in relative coordinates. It is nonempty, compact and shift invariant, since each adjacent-time constraint is closed. Encode the two tape stacks and past branches and record the visits in ordinary units, their copies and second realizations. This map is continuous by geometric decay of stack tails and uniform separation of the tested signs from zero. Omit reference $B$ actions, retain all other actions and mark both slow groups as visited in every letter. The image is a nonempty compact subshift. Each word has a realizing run. Give it the one-sided slow values of Section~\ref{gd:sec} from cycle zero onward. The bounds there give~\eqref{ctl:margin}, so Theorem~\ref{ctl:shadow} supplies a true backward orbit approaching $K$ from outside. This proves instability.
\end{proof}

All three positive answers in Corollary~\ref{main:conseq} are therefore equivalent to mortality on this family. Every point in a compact neighborhood of $K$ avoiding the exceptional corner approaches $K$. The reduction leaves open the fixed-dimension question and the precise arithmetical complexity of uniform attraction for arbitrary rational bimatrix games.

\section{Removing ties against pure actions}\label{iso:strict}

\begin{theorem}\label{iso:thm}
Theorem~\ref{main} and Corollary~\ref{main:conseq} hold even if, against every fixed pure action of the opponent, all of a player's pure payoffs are pairwise distinct.
\end{theorem}

We modify the entries explicitly, preserving the required recurrences.

\subsection{Separating the core entries}

Keep $L=2$ and $n\ge5$. For $1\le l\le n-2$ replace the coefficients of $U_{k-l}$ in~\eqref{C6} and~\eqref{C7} by $\delta_l,\epsilon_l$, respectively. Thus the triples against group $k-l$ for rows $C_k,A_{k+1}$ become $-\delta_l h,-\epsilon_l h$, with indices modulo $n$. Choose positive rationals sufficiently close to the old values subject to
\[
 \sum_{l=1}^{n-2}g^{-l}(\delta_l-\delta)=
 \sum_{l=1}^{n-2}g^{-l}(\epsilon_l-\epsilon)=0.
\]
Then~\eqref{C5} remains exact, the transition matrix remains primitive and the proofs of Sections~\ref{clk:sec} and~\ref{sg:extra} use the new coefficients in the same sums. Signs, switching directions and the negative sums of all $A$ rows in each column persist.

In a fixed core column the ordinary cross-group entries of each type are one component of $h$ times distinct lag variables with a minus sign. Neither affine constraint fixes a coordinate or equates two coordinates. For each $B_i$ row vary $t_{ij}$ independently in its open interval while preserving both endpoints by the formulas following~\eqref{C9}. Each of $r_{ij},s_{ij},t_{ij}$ varies with nonzero slope. The only fixed entries are the three in the same group, the preceding $C$ and the following $A$. The first three are pairwise distinct integers in each column, the preceding $C$ has magnitude at least $p_c$ and is negative, and the following $A$ has magnitude strictly between zero and one. Thus all equalities to exclude are proper affine hyperplanes. Enumerate rational points in the constrained neighborhood to avoid them. Nonzero off-diagonal entries and nonzero $d_i,e_i$ separate the core from the stars for sufficiently small~$\eta$.

\subsection{Two orders for the star penalties}

Choose $\Lambda$ as before, also exceeding five. Take rational numbers $\lambda_i^x,\lambda_i^y\in(0,1)$ strictly increasing within their respective lists,
\[
\begin{array}{ll}
 x:& A_1,B_1,C_1,\ldots,A_{n-1},B_{n-1},C_{n-1},A_0,B_0,C_0,\\
 y:& A_2,B_2,C_2,\ldots,A_{n-1},B_{n-1},C_{n-1},A_0,B_0,C_0,A_1,B_1,C_1 .
\end{array}
\]
Make the following replacements for $i,j\in I_0$,
\[
 \begin{gathered}
 R_{i*}=-\Lambda+\lambda_i^x,\qquad S_{*i}=-\Lambda+\lambda_i^y,\\
 R_{oj}=-\Lambda-2,\quad R_{o*}=-\Lambda+2,\quad
 0<S_{oj}<1,\quad S_{o*}=0,
 \end{gathered}
\]
with the $S_{oj}$ distinct. All pure comparisons are strict. From any profile in a nonstar column $j$ one can reach $(o,*)$ via $(o,j)$. From $(i,*)$ choose $j$ with $M_{ji}<0$ and go first to $(i,j)$. From $(o,*)$ one can reach every $(i,*)$, hence all core cells and $(*,j)$ as in Lemma~\ref{sg:pure}, and each $(o,j)$ from a core cell. Only $(*,*)$ lies outside the sink.

The ratio $x_o/p$ now decays at least as fast as $e^{-(\Lambda-2)t}$. The penalties in~\eqref{sg:ratios} become $\Lambda-\lambda_i^x,\Lambda-\lambda_j^y$, with an additional bounded dummy integral for the column player. In place of the last line of~\eqref{sg:bound} we have
\[
 (\log pq)'\ge\sigma m+\tfrac{\Lambda-1}{2}(p+q)-2\eta D-2x_o .
\]
The final term is integrable. Thus~\eqref{sg:fixed}, the exclusion of concentration and the scaling arguments persist with adjusted constants. Use the new penalties term by term in~\eqref{Z3}. The extra error when estimating $H_x-\eta d\cdot Y+\Lambda Q$ is at most $Q$, and analogously at most $P$ for the column player. Increase the constant in~\eqref{sg:score} accordingly. In~\eqref{sg:budget} use $\Lambda-1$ in place of $\Lambda$ and in~\eqref{sg:loss} use $c_0=\min(\sigma,(\Lambda-1)/4)$ with $\eta D<(\Lambda-1)/4$.

\subsection{Order of the matches}

The same finite interval tests apply with the adjusted bounds. Within each group, on both sides, the relative score of a later action increases strictly against every allowed core action and against the star. At a transition $C_i\to A_{i+1}$ only $C_0\to A_1$ can lose monotonicity on the row side and only $C_1\to A_2$ on the column side. Thus at least one side has a strictly increasing difference with derivative bounded below almost everywhere. That side cannot return to the earlier action. Since a match requires agreement of both sides, the order of all matches is preserved. The budget bounds all remaining mass.

In particular both sides preserve monotonicity on entering and leaving $A_0$. Between its first and last matches no other core action can occur on either side. The identity preceding~\eqref{Z7} still holds with $\Lambda-\lambda^y_{A_0}>0$ in place of $\Lambda$. All earlier duration estimates used only the order of matches and~\eqref{sg:score}, so again $E_*=0$.

In the lift take $x_o=0$. The penalties multiplying $q,p$ in~\eqref{ctl:true} are now fixed vectors. The smooth core is unchanged and the same residual and Lipschitz bounds hold with adjusted constants. The separation argument in Lemma~\ref{end:point} uses only strict negativity of the star penalties and strict inferiority of the dummy to the star in reverse payoffs. This proves Theorem~\ref{iso:thm}.

\section{Finite certificates and their search depth}\label{iso:path}

We use the logarithmic hierarchy of~\cite[Section~4]{YuanSunCertificates} for rational bimatrix payoffs $A,B$ and a sink $H$. We prove that this sufficient test is also necessary on the reduction family. No rank restriction is needed.

A support rectangle $F=I\times J$ is relevant if it meets both $H$ and its complement. On a rectangle disjoint from $H$ we have $Z=1$. Distinguish row and column indices in $E=I\sqcup J$. With the original payoffs, write $p=(x,y)$, $m=|E|$ and
\[
 g_F(p)=\left(((Ay)_k-x^{\mathsf T}Ay)_{k\in I},\
 ((x^{\mathsf T}B)_l-x^{\mathsf T}By)_{l\in J}\right).
\]
On exact support $F$, reversing time cancels the minus sign in the log coordinates, giving
\begin{equation*}
 q_i=-\log p_i,\qquad q'=g_F(p),\qquad
 g_F(p)=\sum_{(i,j)\in F}x_i y_j g_F(i,j).
 \tag{L1}\label{L1}
\end{equation*}

\subsection{A homogeneous differential inclusion}

Define
\[
 D_F(q)=\min_{(i,j)\in F\setminus H}(q_i+q_j),\quad
 U(q)=\{i\in I:q_i=0\},\quad V(q)=\{j\in J:q_j=0\}.
\]
Consider locally Lipschitz paths $q:[0,\infty)\to\R_+^E$ satisfying
\begin{equation*}
 \begin{gathered}
 \min_{i\in I}q_i=\min_{j\in J}q_j=0,\qquad
 D_F(q(0))=1,\qquad D_F(q(s))\ge1,\\
 q'(s)\in\cv\{g_F(i,j):i\in U(q(s)),\ j\in V(q(s))\}\quad\text{a.e.}
 \end{gathered}\tag{T1}\label{T1}
\end{equation*}
These are rescaled coordinates. The active rectangle $U\times V$ lies in $H$.

At a differentiability time with the inclusion, each zero coordinate has derivative zero. Represent $q'$ by a convex combination in~\eqref{T1} and let $\bar x,\bar y$ be its marginals. On $U$ all entries of $A\bar y$ equal the combination's average row payoff. The analogous statement holds on $V$ for the column player. Averaging these equalities against the marginals gives $q'=g_F(\bar x,\bar y)$. Conversely such marginals give an allowed velocity by~\eqref{L1}. Thus if the full payoff equalities on each active rectangle have at most one probability solution, the velocity is constant almost everywhere on each interval with fixed active sets.

\subsection{A hierarchy of linear programs}

\begin{lemma}\label{iso:limit}
It is semidecidable whether no relevant rectangle admits a path satisfying~\eqref{T1}.
\end{lemma}
\begin{proof}
Use a common integer $L$ strictly above all $\|g_F(i,j)\|_\infty$. For each integer $n>4L$ and each relevant $F$, take nodes $q^r\ge0$ at $r/n$ for $0\le r\le n^2$. Require the first line of~\eqref{T1} at the nodes. On each step choose a nonempty subrectangle $U\times V\subseteq F\cap H$ and require
\begin{equation*}
 q_i^r\le2L/n\quad(i\in U\sqcup V),\qquad
 n(q^{r+1}-q^r)\in\cv\{g_F(i,j):i\in U,\ j\in V\}.
 \tag{T2}\label{T2}
\end{equation*}
Each level is a finite disjunction of rational linear programs. The initial cap $3+2Ln$ in~\cite[Lemma~4.2]{YuanSunCertificates} is optional. Translate any coordinate initially above the cap down by a constant to start there. It stays above one over the entire grid and never enters a selected rectangle. A level is infeasible if all choices on all relevant rectangles fail. A path gives feasibility at every level. On a step take the rows and columns ever at zero during that step. Each starts at most $L/n$ above zero. Their product is contained in $H$ by the bound on $D_F$. Integrate the inclusion.

Conversely suppose arbitrarily large levels are feasible. Fix a recurring rectangle and take a subsequence of initial values converging coordinatewise in $[0,\infty]$. Delete actions with infinite limits. At least one zero on each side and a forbidden cell attaining initial sum one survive, passing to a subsequence if needed. By the speed bound, deleted actions eventually play no part in the convex combinations on any compact interval. The remaining coordinates of the linear interpolants converge locally uniformly along a diagonal subsequence. The node constraints pass to every time, possibly on a smaller relevant rectangle. At a differentiability time every strictly positive limiting coordinate is excluded from nearby step velocities for all sufficiently fine grids. Take limits of secant slopes on that neighborhood, then shrink it. Closed convexity gives~\eqref{T1}. Thus search until a whole level is infeasible.
\end{proof}

\begin{lemma}\label{iso:holder}
If no path~\eqref{T1} exists, there are $r,\lambda>0$ and $0<\theta<1$ such that for every sufficiently small payoff perturbation, keeping $H$ fixed, the corresponding forward flow satisfies
\begin{equation*}
 0\le Z(p)\le r\quad\Longrightarrow\quad
 Z(\varphi_t p)\le Z(p)^\theta e^{-\lambda t}\qquad(t\ge0).
 \tag{T3}\label{T3}
\end{equation*}
\end{lemma}
\begin{proof}
Take an infeasible level $n$. Relax the two minima to be at most $\delta$, the forbidden sums to be at least $1-\delta$, and the initial minimum forbidden sum to be at most $1+\delta$. Allow each step velocity to lie within $\delta$ in maximum norm of the stated convex hull. Keep nonnegativity and the left-endpoint thresholds in~\eqref{T2}. For some rational $0<\delta<\min(1/2,1-4L/n)$ the level remains infeasible. Indeed the feasible values of $\delta$ form a finite union of projections of closed polyhedra, hence a closed set missing zero. Search dyadic values. Take perturbations small enough that $L$ still bounds the speeds and all pure growth vectors change by at most $\delta/2$.

Put $\beta=1-\delta$. We claim that if $s=-\log Z(p)$ is finite and sufficiently large, then within backward time $ns$ this value falls to $\beta s$. Otherwise rescale a backward segment by $Q_i(u)=-s^{-1}\log p_i(su)$ for $0\le u\le n$. Its support is relevant. The minima on each side are at most $(\log m)/s$, and $D_F(Q)$ differs from $-s^{-1}\log Z(p(su))$ by between zero and $(\log|F|)/s$. Thus the relaxed node conditions hold for large~$s$.

On each step choose all coordinates at most $2L/n$ at the left endpoint. These sets are nonempty and their product is contained in $H$ since $4L/n<1-\delta$. Omitted coordinates exceed $L/n$ throughout the step, so the omitted probability mass is at most $m e^{-sL/n}$. Renormalizing the retained pure pairs in~\eqref{L1} changes the velocity by at most $2Lm e^{-sL/n}$. Choose $s_0$ uniformly large enough that this is at most $\delta/2$ and both logarithmic errors are below $\delta$ whenever $s\ge s_0$. The averaged velocities satisfy the relaxed test, a contradiction.

Now put $s(t)=-\log Z(\varphi_t p)$ in forward time. Each forbidden cell has logarithmic speed at most $2L$ in absolute value when positive, hence $|s'|\le2L$. If $s(0)>(1+2Ln)s_0$, the value cannot first fall to $s_0$. If the first hitting time were at least $ns_0$, looking backward would give an earlier smaller value. Otherwise the speed bound fails. From time $t$ iterate the backward drop, multiplying the current value by $\beta$ in time at most $n$ times that value, stopping when the last step is cut short by time zero. The geometric sum and the speed bound on the final piece give
\[
 t\le ns(t)/(1-\beta),\qquad s(0)\le(1+2Ln)s(t).
\]
Average the two lower bounds on $s(t)$ to obtain~\eqref{T3} with $\theta=1/(2(1+2Ln))$, $\lambda=\delta/(2n)$ and any $0<r<e^{-(1+2Ln)s_0}$. Face invariance covers $Z=0$.
\end{proof}

\subsection{Completeness on the constructed family}\label{iso:reduction}

\begin{proposition}
On the reduction family the following are equivalent.
\[
 \mathcal T\text{ is mortal}\quad\Longleftrightarrow\quad
 K\text{ attracts}\quad\Longleftrightarrow\quad
 \text{some level of~\eqref{T2} is infeasible}.
\]
Thus positive instances satisfy~\eqref{T3} robustly. For general rational bimatrix games with a specified sink, absence of a path~\eqref{T1} is~$\sig$-complete.
\end{proposition}
\begin{proof}
By Theorem~\ref{main} and Lemma~\ref{iso:holder} it remains to show that a path~\eqref{T1} implies immortality. Write its coordinates as $z_i^x,z_j^y$. Its rectangle contains both stars since only $(*,*)$ is forbidden.

Almost everywhere choose probabilities $x,y$ on the zero coordinates with $z'=g_F(x,y)$ as above. For measurability, on each active rectangle enumerate the affinely independent subsets of the pure growth vectors. Take the first whose convex hull contains $z'$ and form the marginals of its unique barycentric coordinates. These operations require only finitely many linear tests and affine formulas. Now $p=x_*,q=y_*$ satisfy $pq=0$ almost everywhere because $z_*^x+z_*^y\ge1$. These probabilities are coefficients of the inclusion.

Use them to define $X,Y,P,Q,O$ and the joint integrals. In~\eqref{sg:ratios} replace the log ratios by $z_*^x-z_i^x,z_*^y-z_j^y$ and the initial constants by the corresponding initial differences. Replace $-\log p,-\log q$ throughout the estimates by $z_*^x,z_*^y$. The identities follow by subtracting components of $z'=g_F(x,y)$. In particular the derivative bounded below in~\eqref{sg:bound} is now $-(z_*^x+z_*^y)'$. If present, $z_o^x-z_*^x$ grows at a uniformly positive rate, so eventually $x_o=0$ almost everywhere. The upper bound for each difference in Lemma~\ref{sg:freeze} follows from nonnegativity of the coordinates. A strictly negative difference forces the corresponding probability to be zero, which suffices in place of exponential smallness.

On the tail the minimum coordinate on each side is zero, giving the maximum identities~\eqref{Z3} upon scaling. A strict score gap on a neighborhood forces zero probability there. Thus the marginal and matched endpoint equalities,~\eqref{sg:score} and the loss estimate hold. The grid and subsequent arguments in Section~\ref{sg:extra} use only these estimates, nonnegativity and the integrals of the probabilities. They apply at the very same fixed $\eta$, also with the modified penalties of Section~\ref{iso:strict}. We recover a complete clock satisfying~\eqref{Z2}, hence immortality by Lemmas~\ref{gd:tests} and~\ref{pr:circuit}. Lemma~\ref{iso:limit} gives enumerability and the reduction gives hardness.
\end{proof}

\begin{corollary}\label{bound:limit}
Even on the strict family of Section~\ref{iso:strict}, no total computable function of the entire rational payoff table bounds the first infeasible level on every positive instance.
\end{corollary}
\begin{proof}
Such a bound would decide mortality. Construct the table, compute the bound and test every level up to it. An infeasible level occurs within the bound exactly in the mortal case.
\end{proof}

Thus it is undecidable to distinguish the robust estimate~\eqref{T3} from the existence of a backward orbit approaching $K$ from outside, even under the promise that one holds. For unrestricted tables the completeness result concerns absence of paths for the inclusion. For instance, the critical games in~\cite[Theorem~1.1(ii)]{YuanSunThreshold} attract too slowly for~\eqref{T3}, so all levels there are feasible. The general $\Sigma^0_3$ upper bound for attraction of a sink content follows from~\cite[Theorem~1.3]{YuanSunArithmetic} and Lemma~\ref{pre:face}. The exact level for bimatrix games remains open.

\subsection*{An exact finite example}

Run \texttt{python3 anc/exact\_checks.py} with the Python standard library. The example has $n=5$, $g=32$, $L=2$, one reference group, a constant position and its test copy, then two slow groups. Both constant rules have intercept $(1-\rho)/8$, no other input and threshold $1/16$. Their bounded two-sided output is $1/8$. The reference $B$ row remains present. After separating payoffs the game has size $17\times16$ and its unique sink contains $271$ vertices.

The program checks the core signs, affine inputs, normalized durations, test vectors and scores at the beginning, midpoint and end of every nonempty segment for nine cycles in each of two runs. The first uses zero slow outputs. The second starts at $(\rho/8,\rho/8)$, with score offsets $1/16384$ and $1/1024$ on the two slow $B$ rows, and iterates~\eqref{gd:slow} exactly. This positive seed lies between positive multiples of the Perron vector, so positivity of the matrix gives the same decay rate. The option \texttt{-{}-json} exports both original payoff matrices as rational strings with zero-based indices. The star has index $15$ and the dummy row index $16$.

This example checks finite algebra and the graph for a constant program. Its parameter satisfies the comparison and separation bounds. The script does not compute the general extraction cutoff, translate an arbitrary machine or verify an infinite orbit.

\end{document}